\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,mathrsfs}
\usepackage[OT2,OT1]{fontenc}
\DeclareSymbolFont{cyrletters}{OT2}{wncyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathalpha}{cyrletters}{"58}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=2}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{2.5pc}{3pc}{}}
\makeatother
\newcommand{\cE}{\mathcal E}
\newcommand{\rad}{\operatorname{rad}}
\title[The first moment of elliptic curve $L$-functions]
{The first moment of elliptic curve $L$-functions\\in the height family}
\author{Bingrong Huang}
\address{Data Science Institute \& School of Mathematics, Shandong University,
Jinan, Shandong 250100, China}
\curraddr{Department of Mathematics, Princeton University, Fine Hall,
Washington Road, Princeton, NJ 08544, USA}
\email{brhuang@sdu.edu.cn}
\hypersetup{pdftitle={The first moment of elliptic curve L-functions in the height family},
pdfauthor={Bingrong Huang}}
\date{\today}
\subjclass[2020]{11G05, 11G40, 11M41}
\keywords{Elliptic curves, $L$-functions, central values, first moments,
naive height}
\begin{document}
\raggedbottom
\begin{abstract}
\emergencystretch=1em
We give unconditional bounds for the first moment of central $L$-values
over rational elliptic curves of naive height at most $X$.
For every $\varepsilon>0$, we prove a lower bound of order
$X^{5/6}/(\log X)^{101/18+\varepsilon}$ and an upper bound of order
$X^{5/6}\sqrt{\log X}\log\log X$.
This proves the first moment conjecture of
Park, Poonen, Voight and Wood.
Under the Birch and Swinnerton-Dyer conjecture, the average order of
the Tate--Shafarevich group over the same family, counted as zero for
curves of positive rank, is $X^{1/12+o(1)}$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}\label{sec:introduction}
For elliptic curves of rank zero, the Birch and Swinnerton-Dyer
conjecture (BSD) \cite{BSD} relates central $L$-values to the orders
of Tate--Shafarevich groups. We prove the first moment conjecture
of Park, Poonen, Voight and Wood \cite[Conjecture~6.3.2]{PPVW}
for rational elliptic curves ordered by naive height; see also
Young \cite[Conjectures~1.1 and~1.3, with $k=1$]{YoungMoments}
for conjectural asymptotic formulas in families with fixed
congruence conditions.

\subsection{The family and the main results}
Let $\cE(X)$ consist of the nonsingular equations
\begin{gather}
 E_{a,b}:y^2=x^3+ax+b,\qquad
 \max(4|a|^3,27b^2)\le X,\notag\\
 a,b\in\mathbb Z,\qquad
 p^4\nmid a\ \text{or}\ p^6\nmid b\quad(\text{every }p).\label{eq:family}
\end{gather}
The last condition means that the Weierstrass equation is primitive at every prime.
These are unique representatives of rational isomorphism classes.
For such a curve, write $h(E)=\max(4|a|^3,27b^2)$.
We use the normalization
\[
 L(s,E)=\sum_{n\ge1}\lambda_E(n)n^{-s},\qquad
 \lambda_E(n)=a_n(E)/\sqrt n,
\]
where $a_n(E)$ are the Fourier coefficients of the normalized
weight two newform associated with $E$ by modularity
\cite[Theorem~A]{BCDT}. The series converges for $\Re s>1$, and
the central point is $1/2$.
Let $N_E$ be the conductor and let $\epsilon_E\in\{\pm1\}$ be the
root number, the sign in the functional equation. In particular,
$\epsilon_E=-1$ forces $L(1/2,E)=0$. We have
\begin{equation}\label{eq:count-conductor}
 |\cE(X)|=\frac{2^{4/3}}{3\sqrt3\,\zeta(10)}X^{5/6}
 +O(X^{1/2}),
 \qquad N_E\le32X.
\end{equation}
The counting formula follows by M\"obius inversion, as in
\cite[Lemma~4.3]{Brumer}, with fixed changes in the box dimensions.
The conductor bound follows from the fact that the conductor divides
the minimal discriminant \cite[Proposition~C.16.2]{Silverman}.
Hasse's bound \cite[Theorem~V.1.1]{Silverman} and the Euler factors
give $|\lambda_E(n)|\le\tau(n)$, where $\tau(n)$ is the divisor
function. We also use the nonnegativity $L(1/2,E)\ge0$, which follows
from the Waldspurger formula in the form of
\cite[Theorem~4.1]{BM}.

Our main result is the following.
\begin{theorem}\label{thm:first-moment}
For every $\varepsilon>0$ and all sufficiently large $X$,
\begin{equation}\label{eq:first-moment-bounds}
 \frac{X^{5/6}}{(\log X)^{101/18+\varepsilon}}
 \ll_\varepsilon\sum_{E\in\cE(X)}L(1/2,E)
 \ll X^{5/6}\sqrt{\log X}\log\log X.
\end{equation}
\end{theorem}

\begin{remark}\label{rem:rh-upper}
Assume the generalized Riemann hypothesis (GRH) for the standard
and symmetric square $L$-functions of $E\in\cE(X)$.
Adapting the logarithmic majorants of Soundararajan and
Chandee \cite{Soundararajan,Chandee}, together with Harper's
method of truncated exponential sums \cite[Sections~3 and~4]{Harper},
to this height family may give
\begin{equation}\label{eq:grh-first-moment}
 \sum_{E\in\cE(X)}L(1/2,E)\ll X^{5/6}.
\end{equation}
For the Riemann hypothesis for elliptic curve $L$-functions, see
\cite[Theorem~1.1]{OpenAIRH}.
\end{remark}

Let $\Sha(E)$ denote the Tate--Shafarevich group of $E/\mathbb Q$.
Following \cite[Section~6.4]{PPVW}, define its rank zero part by
\begin{equation}\label{eq:sha-zero}
 \Sha_0(E)=
 \begin{cases}
  \#\Sha(E),&\operatorname{rank}E(\mathbb Q)=0,\\
  0,&\operatorname{rank}E(\mathbb Q)>0.
 \end{cases}
\end{equation}
We obtain the following consequence.

\begin{corollary}\label{cor:sha-average}
Assume BSD. Then
\begin{equation}\label{eq:sha-average}
 \frac1{|\cE(X)|}\sum_{E\in\cE(X)}\Sha_0(E)=X^{1/12+o(1)}
 \qquad(X\to\infty).
\end{equation}
\end{corollary}

\begin{remark}\label{rem:recent-bsd}
The BSD assumption in Corollary~\ref{cor:sha-average} includes
the leading coefficient formula in rank zero, as in
\cite[Section~6.4]{PPVW}.
For the rank equality and the finiteness of $\Sha(E)$, see
\cite[Theorem~1.1]{OpenAIBSD} and \cite[Theorem~1.1]{OpenAISha},
respectively.
\end{remark}

\begin{remark}\label{rem:derivative-moment}
The method also applies to the first central derivative.
Assuming GRH for Dirichlet $L$-functions and for elliptic curve
$L$-functions and their symmetric squares, we may obtain, for every
$\varepsilon>0$ and all sufficiently large $X$,
\[
 \frac{X^{5/6}}{(\log X)^{23}\log\log X}
 \ll\sum_{\substack{E\in\cE(X)\\\epsilon_E=-1}}L'(1/2,E)
 \ll_\varepsilon X^{5/6}(\log X)^{1+\varepsilon}.
\]
\end{remark}

\subsection{Previous results and conjectures}
Brumer \cite[Corollary~4.9]{Brumer} and
Heath-Brown \cite[Theorem~1]{HeathBrownRank} bounded average analytic
ranks in height families under GRH. Young
\cite[Theorem~3.1]{YoungDensity} proved a density theorem for
low-lying zeros in a family with two parameters under GRH for
Dirichlet $L$-functions. Baier and Zhao
\cite[Theorem~1]{BaierZhao} proved an unconditional density theorem
for a family with two parameters.
Bhargava and Shankar \cite[Theorem~6]{BhargavaShankar} proved
unconditionally that a positive proportion of elliptic curves
ordered by naive height have nonzero central value.

Young \cite[Theorem~1.5]{Young} proved an asymptotic for the first moment
over a smoothly weighted family with two parameters under GRH
and the additional weighted root number cancellation hypothesis
in equation~(5) of that paper. His family is supported in the
positive quadrant and satisfies $b$ odd and
$p^2\mid a\Longrightarrow p^3\nmid b$ for every prime $p$.

Park, Poonen, Voight and Wood \cite[Conjecture~6.3.2]{PPVW}
conjectured $\sum_{E\in\cE(X)}L(1/2,E)=X^{5/6+o(1)}$
for this height family:
their $L(E,1)$ is our $L(1/2,E)$, and \eqref{eq:count-conductor}
converts their average to our sum. They further conjectured that
the average is $\asymp1$ \cite[Remark~6.3.4]{PPVW}.

Using the moment recipe of Conrey, Farmer, Keating,
Rubinstein and Snaith \cite[Section~4.1]{CFKRS}, Young
\cite[Conjectures~1.1 and~1.3]{YoungMoments} computed the arithmetic
factors in conjectural moment asymptotics for coefficient boxes
with fixed congruence conditions. At $k=1$, these formulas predict
an explicit positive limiting mean.

For quadratic twists of a fixed holomorphic Hecke cusp form of
level one and weight divisible by $4$, Shen \cite[Theorem~1.1]{Shen}
proved a smoothed first moment asymptotic, and Li
\cite[Theorem~1.1]{Li} proved a second moment asymptotic.


\subsection{Ideas of the proof}
Following Young \cite[Section~1.2]{Young}, we use the asymmetric
approximate functional equation. It expresses $L(1/2,E)$ as a
long smoothed sum and a shorter dual sum multiplied by the root
number. For the lower bound, we obtain a positive mean for the
long sum and make the dual contribution smaller by averaging
over small quadratic twists.

To obtain the positive main term, we take the long sum at height
$Y$ to have length slightly larger than $Y^{2/3}$.
Extending the coefficients periodically
to integer Weierstrass models permits Poisson summation in $a,b$.
The Fourier analysis of Young
\cite[Sections~5.2 and~5.3]{YoungDensity} and Baier and Zhao
\cite[Sections~2 and~6]{BaierZhao}, combined with Gallagher's
hybrid large sieve \cite[Theorem~3]{Gallagher}, gives a positive
main term of order $Y^{5/6}$, uniformly for each small prime
twist (Lemma~\ref{lf:main}).

To control the dual contribution, we average over quadratic twists
$E^{(d)}:y^2=x^3+d^2ax+d^3b$, where
$d\asymp(\log Y)^{1+\delta}$ is prime, $\delta>0$ is small,
$d\equiv1\pmod{24}$ and $d\nmid\Delta_E$.
Group the curves by the squarefree part of $|\Delta_E|/N_E$.
The root number formula \cite[equation~(1.1)]{HeathBrownRank}
expresses the change under twisting as a quadratic character of
$\Delta_E$ times a factor depending only on the class and $d$.
Lemma~\ref{cov:hybrid} bounds the second moment of the sum over
twists linearly in the number of twisting primes, apart from
logarithmic factors. The positive main term grows linearly in
that number, so Cauchy's inequality gives a square root saving
in the number of twists relative to the main term.
For small squarefree parts, we sum the square roots of the class
counts. For large squarefree parts, Lemma~\ref{tail:ratio} gives
sparsity, which we combine with the individual short second
moment. These estimates make the total dual contribution smaller
than the main term.

The resulting positive sum includes nonprimitive models and
repeated representations of the same twisted curve. The upper
bound controls the contribution from large changes of scale in
the Weierstrass equation.
For the remaining models, we bound the total weight with which
each curve is counted. Since central values are nonnegative,
dividing by this bound gives a lower bound for their sum over
distinct curves. Twisting increases the height by $d^6$; this
increase and the representation weights account for the
logarithmic loss in
\eqref{eq:first-moment-bounds}.

For the upper bound, we combine the mean of the untwisted long sum with
the short second moment in Lemma~\ref{log:short-second}.
Cauchy's inequality contributes $\sqrt{\log X}$; Mellin inversion,
which separates the varying conductor, contributes $\log\log X$.

\subsection{Notation}\label{sec:notation}
We write $\Delta(a,b)=-16(4a^3+27b^2)$ for the discriminant
of $y^2=x^3+ax+b$, and $\Delta_E$ for the discriminant of the
representative of $E$ chosen in \eqref{eq:family}.
The symbols $N_E$ and $\epsilon_E\in\{\pm1\}$
denote the arithmetic conductor and the root number, respectively;
the latter is the sign in the functional equation.

For a positive integer $n$, its radical is
$\rad(n)=\prod_{p\mid n}p$, with $\rad(1)=1$, and its squarefree
part is $\prod_{v_p(n)\text{ odd}}p$, where $v_p(n)$ is the exponent
of $p$ in $n$. We use $\omega(n)$ for the number of distinct prime
divisors, and write $\mathrm{e}(t)=\exp(2\pi i t)$ and
$\mathrm{e}_m(t)=\mathrm{e}(t/m)$ for $m\ge1$.

\section{Preliminaries}\label{sec:preliminaries}

\subsection{Periodic extensions of the coefficients}\label{sec:formal-coefficients}
Let $w\in C_c^\infty(\mathbb R^2)$ be nonnegative.
Write $w_X(a,b)=w(a/(X/4)^{1/3},b/(X/27)^{1/2})$.
Fixed positive changes in these scales do not affect our estimates.

To apply Poisson summation in $a,b$, we extend the coefficients
to all integer pairs, including singular and nonprimitive equations.
In the auxiliary sums, we retain primitivity at $2$ and $3$,
where the local Euler factors are treated separately, by inserting
\[
 \kappa(a,b)=
 \begin{cases}
  1,&p^4\nmid a\ \text{or}\ p^6\nmid b
       \quad\text{for each }p\in\{2,3\},\\
  0,&p^4\mid a\ \text{and}\ p^6\mid b
       \quad\text{for some }p\in\{2,3\}.
 \end{cases}
\]
Thus $\kappa(a,b)=1$ on $\cE(X)$, while the auxiliary sums still
allow nonprimitive equations at primes $p>3$. For nonsingular
pairs, we return to primitive representatives by the change of
variables in \eqref{eq:scaling}.

Define coefficients $\lambda_{a,b}(n)$ that are multiplicative in
$n$ and periodic in $a,b$. On primitive nonsingular equations
they agree with the coefficients of the elliptic curve.
For $p>3$, use the normalized trace function from
\cite[Section~5.3, Lemma~5.6]{YoungDensity},
\begin{equation}\label{raw:local-trace}
 \lambda_{a,b}(p)=-\frac1{\sqrt p}
       \sum_{x\bmod p}\left(\frac{x^3+ax+b}{p}\right),
\end{equation}
and define its higher prime powers by
\begin{equation}\label{eq:formal-local-factor}
 \sum_{j\ge0}\lambda_{a,b}(p^j)T^j
 =\left(1-\lambda_{a,b}(p)T
              +\mathbf1_{p\nmid\Delta(a,b)}T^2\right)^{-1}.
\end{equation}
At $2,3$, on $\kappa=1$, use the actual coefficients of the
minimal model. They have a fixed period independent of the index,
as proved in Lemma~\ref{lem:small-prime-period}; extend them periodically
to singular pairs. We may take the common period to be
$c_0=2^7 3^7$. On $\kappa=0$, take the Euler factors
at 2 and 3 to be one.

Define
\[
 \lambda^0_{a,b}(n)=\kappa(a,b)\lambda_{a,b}(n).
\]
These coefficients are real, satisfy
$|\lambda_{a,b}(n)|\le\tau(n)$ and
$|\lambda^0_{a,b}(n)|\le\tau(n)$, and obey
$\lambda^0_{a,b}(1)=\kappa(a,b)$. On every curve in
\eqref{eq:family}, $\lambda^0_{a,b}(n)=\lambda_E(n)$.

\subsection{The local factors at 2 and 3}\label{sec:small-primes}
\begin{lemma}[Periodicity at 2 and 3]\label{lem:small-prime-period}
Let $p\in\{2,3\}$. For a nonsingular integral short Weierstrass equation
primitive at $p$, the local Euler factor is determined by
$(a,b)\bmod p^7$. In particular, the coefficients
$\lambda_E(p^j)$ have this common period for all $j\ge0$.
\end{lemma}

\begin{proof}
We use the standard change of variables formulas and the integrality
of changes to minimal models in
\cite[Chapter~III, Table~3.1, and Proposition~VII.1.3(d)]{Silverman}.
Let $p=2$ or $3$ and suppose the Weierstrass equation is primitive at $p$.
If a change to a minimal integral model has scaling valuation $e$,
then $c_4=-48a$ and $c_6=-864b$ give
\begin{gather*}
 4e\le v_p(c_4),\qquad 6e\le v_p(c_6),\\
 e\ge2\ \Longrightarrow\quad
 \begin{cases}
  v_2(a)\ge4,\ v_2(b)\ge7,&p=2,\\
  v_3(a)\ge7,\ v_3(b)\ge9,&p=3.
 \end{cases}
\end{gather*}
Primitivity therefore forces $e\le1$.

For a possible division by $p$, write
$x=p^2x'+r$, $y=p^3y'+p^2sx'+t$. The new coefficients are
\begin{align*}
 a_1'&=2s/p,&a_2'&=(3r-s^2)/p^2,&a_3'&=2t/p^3,\\
 a_4'&=(3r^2+a-2st)/p^4,&
 a_6'&=(r^3+ar+b-t^2)/p^6.
\end{align*}
Integrality of $a_1',a_3'$ and then $a_2'$ implies
\[
 (r,s,t)\in
 \begin{cases}
  \mathbb Z_2\times\mathbb Z_2\times4\mathbb Z_2,&p=2,\\
  3\mathbb Z_3\times3\mathbb Z_3\times27\mathbb Z_3,&p=3.
 \end{cases}
\]
All denominators divide $p^6$, so $r,s,t\bmod p^7$ suffice to test
integrality and determine the resulting coefficients modulo $p$.
These tests depend only on $a,b\bmod p^7$, and a successful division
is already minimal.

For two congruent primitive pairs choose the same first successful
triple in a fixed ordering, or the original equation if none succeeds.
Their minimal reductions modulo $p$ coincide, including the splitness
of a node. Hence their local Euler factors agree, proving the claimed
period for all coefficients $\lambda(p^j)$.
Combining the two primes with the indicator $\kappa$ gives the
common period $c_0=2^7 3^7$.
Singular residue representatives are extended using a nonsingular
lift in the same class; the preceding construction makes the local
factor independent of the lift.
\end{proof}

\subsection{Euler factors and the functional equation}\label{sec:functional-equation}
For an elliptic curve, write
\[
 S_T(E)=\sum_{n\ge1}\frac{\lambda_E(n)}{\sqrt n}\mathrm{e}^{-2\pi n/T}.
\]
Define $S_T^0(a,b)$ by the same smoothed sum with the coefficients
$\lambda^0_{a,b}(n)$.

Every nonsingular pair with $\kappa(a,b)=1$ has a unique expression
\begin{equation}\label{eq:scaling}
 (a,b)=(v^4a_0,v^6b_0),\qquad (v,6)=1,
\end{equation}
where the Weierstrass equation for $E=E_{a_0,b_0}$ is primitive at every prime.
The weight is exactly $w_{X/v^{12}}(a_0,b_0)$.
Its support gives $v\ll_w X^{1/12}$ and
\begin{equation}\label{eq:scaled-conductor}
 N_E\ll_w X/v^{12}.
\end{equation}

For the primitive representative $E=E_{a_0,b_0}$, we also write
$w_Y(E)=w_Y(a_0,b_0)$.
To remove the Euler factors at primes dividing $v$, define
\begin{equation}\label{eq:deletion}
 P_{E,v}(s)=\prod_{p\mid v}
 \left(1-\frac{\lambda_E(p)}{p^s}
             +\frac{\mathbf1_{p\nmid N_E}}{p^{2s}}\right)
 =\sum_{d\mid\rad(v)^2}\rho_{E,v}(d)d^{-s}.
\end{equation}
The Dirichlet series with coefficients $\lambda^0_{a,b}(n)$ satisfies
\begin{equation}\label{eq:formal-L}
 L^0_{a,b}(s)=P_{E,v}(s)L(s,E).
\end{equation}
Indeed, at $p\mid v$ the equation reduces to a cusp and the local
factor defined in \eqref{eq:formal-local-factor} is one; all other
local coefficients agree with those of $E$.

Every factor in $P_{E,v}(1/2)$ is strictly positive.
At a good prime,
\[
 1-\lambda_E(p)p^{-1/2}+p^{-1}
 \ge(1-p^{-1/2})^2>0.
\]
At a multiplicative prime it is $1\mp p^{-1}>0$, and at an additive
prime it is one. For the weight $w\ge1$ on $[-1,1]^2$ used in the upper bound,
the nonnegativity of $L(1/2,E)$ therefore gives
\begin{equation}\label{eq:positive-enlargement}
 0\le\sum_{E\in\cE(X)}L(1/2,E)
 \le\sum_{\Delta(a,b)\ne0}w_X(a,b)L^0_{a,b}(1/2).
\end{equation}
The terms with $\kappa=0$ are defined to be zero.

\begin{lemma}[Asymmetric approximate functional equation]\label{lem:asymmetric-AFE}
For every elliptic curve $E/\mathbb Q$ and every $T>0$,
\begin{equation}\label{eq:AFE}
 L(1/2,E)=S_T(E)+\epsilon_E S_{N_E/T}(E).
\end{equation}
If $(a,b)$ is nonsingular with $\kappa(a,b)=1$ and is written
as in \eqref{eq:scaling}, then, for every $U>0$,
\begin{equation}\label{eq:deleted-AFE}
 L^0_{a,b}(1/2)=S_U^0(a,b)+
 \epsilon_E\sum_{d\mid\rad(v)^2}
       \frac{\rho_{E,v}(d)}{\sqrt d}S_{N_Ed/U}(E).
\end{equation}
\end{lemma}

\begin{proof}
Identity \eqref{eq:AFE} is the asymmetric approximate functional
equation in \cite[Section~1.2, equation~(1), with $G=1$]{Young}.
Multiplying the Dirichlet series by \eqref{eq:deletion} gives
\[
 S_U^0(a,b)=\sum_{d\mid\rad(v)^2}
       \frac{\rho_{E,v}(d)}{\sqrt d}S_{U/d}(E).
\]
Applying \eqref{eq:AFE} with $T=U/d$ gives
\begin{align*}
 L^0_{a,b}(1/2)
 &=\sum_{d\mid\rad(v)^2}\frac{\rho_{E,v}(d)}{\sqrt d}
       \bigl(S_{U/d}(E)+\epsilon_E S_{N_Ed/U}(E)\bigr)\\
 &=S_U^0(a,b)+\epsilon_E
       \sum_{d\mid\rad(v)^2}\frac{\rho_{E,v}(d)}{\sqrt d}
       S_{N_Ed/U}(E),
\end{align*}
by \eqref{eq:formal-L} and the preceding identity.
\end{proof}

\begin{lemma}[Bounds for $P_{E,v}$]\label{lem:deletion-bounds}
Uniformly for elliptic curves $E$ and integers $v\ge1$,
\begin{equation}\label{eq:rho-bound}
 \sum_{d\mid\rad(v)^2}\frac{|\rho_{E,v}(d)|}{\sqrt d}
 \le\prod_{p\mid v}(1+2p^{-1/2}+p^{-1})=:F(v).
\end{equation}
The product also gives individual coefficient majorants independent
of $E$. For every $W\ge1$,
\begin{equation}\label{eq:deletion-average}
 \sum_{v\le W}F(v)\ll W,\qquad
 \sum_{v>W}\frac{F(v)}{v^{10}}\ll W^{-9}.
\end{equation}
For a pair in \eqref{eq:scaling} with $w_X(a,b)\ne0$,
every $U>0$ and $d\mid\rad(v)^2$ satisfy
\begin{equation}\label{eq:dual-length}
 N_Ed/U\ll_w X/(Uv^{10}).
\end{equation}
\end{lemma}

\begin{proof}
The local Euler factors and Hasse's bound give
\[
 \sum_{d\mid\rad(v)^2}\frac{|\rho_{E,v}(d)|}{\sqrt d}
 \le\prod_{p\mid v}(1+|\lambda_E(p)|p^{-1/2}+p^{-1})
 \le F(v).
\]
The coefficient majorants are independent of $E$. Expanding the
product over squarefree divisors yields
\begin{align*}
 \sum_{v\le W}F(v)
 &=\sum_{\substack{d\le W\\d\text{ squarefree}}}
      \left\lfloor\frac Wd\right\rfloor
      \prod_{p\mid d}(2p^{-1/2}+p^{-1})\\
 &\le W\prod_p(1+2p^{-3/2}+p^{-2})\ll W.
\end{align*}
Partial summation proves the second estimate in \eqref{eq:deletion-average}:
\[
 \sum_{v>W}\frac{F(v)}{v^{10}}
 \le10\int_W^\infty t^{-11}\sum_{v\le t}F(v)\,\mathrm{d}t
 \ll W^{-9}.
\]
Finally, $d\mid\rad(v)^2$ implies $d\le v^2$.
Combining this with \eqref{eq:scaled-conductor} gives
\[
 \frac{N_Ed}{U}\le\frac{N_Ev^2}{U}\ll_w\frac{X}{Uv^{10}}.
\]
This proves \eqref{eq:dual-length} and completes the proof.
\end{proof}

\section{The lower bound}\label{sec:lower-bound}

At height $Y$ before twisting, the asymmetric approximate functional equation
with $U=Y^{2/3+1/1000}$ separates a smoothed sum with a positive mean
from a shorter dual sum multiplied by the root number. Lemma~\ref{lf:main} supplies the
positive main term. We average over small prime quadratic twists:
the second moment estimate of Lemma~\ref{cov:hybrid} and the count
for large squarefree parts of $|\Delta_E|/N_E$ in Lemma~\ref{tail:ratio} make the dual
contribution smaller than this main term.

\subsection{The periodic coefficient estimate}\label{raw:section}
Using the coefficients of Section~\ref{sec:formal-coefficients}, we
bound the errors from Poisson summation in the mean of the long sum
and the correlations of the short twisted sums.
The dependence on $c$ allows extra twisting primes.

\begin{lemma}[Periodic coefficient estimate]\label{raw:periodic}
Let $c=c_0c_1$, where $c_0$ is the fixed period at 2 and 3,
$c_1$ is squarefree and $(c_1,6)=1$. Let
$G(a,b)$ have period $c$ in both variables and satisfy $|G|\le1$.
Let $b_r$ be arbitrary coefficients with a fixed divisor bound, supported on
squarefree $r>1$, $(r,c)=1$, $P<r\le2P$. For $A,B\ge1$, set
\[
 \mathcal A_c=\frac1{AB}\sum_{a,b\in\mathbb Z}
 G(a,b)w(a/A,b/B)
 \sum_{r\asymp P}\frac{b_r\lambda_{a,b}(r)}{\sqrt r}.
\]
For every $\eta>0$,
\begin{align}\label{raw:periodic-bound}
 |\mathcal A_c|\ll_{\eta,w,c_0}(cPAB)^\eta\bigg[&
 c^{3/2}\left(\frac P{\sqrt A B}+\frac P{A^2}\right)
 +c^{1/2}\frac{\sqrt P}{A}+c\frac{\sqrt P}{B}\notag\\
 &+c^3P^{3/2}\left(\frac1{\sqrt A B^2}+\frac1{A^2B}\right)\bigg].
\end{align}
The implied constant also depends on the fixed divisor bound for $b_r$.
\end{lemma}

We first bound the character moments and Mellin kernel, then the
sums over nonzero Fourier frequencies. Poisson summation will give
Lemma~\ref{raw:periodic} from these bounds.

\begin{lemma}[Dirichlet character moments]\label{lem:raw-character-moments}
Let $q,\ell\ge1$ satisfy $q\mid\ell$ and $\ell\le c_0q$.
Fix a character $\xi$ modulo $\ell$, and define
$\rho_\chi=\overline\chi^{\,3}\xi$ after lifting $\chi\bmod q$
to modulus $\ell$.
For $P\ge1$, let
\[
 D_\chi(s)=\sum_{P<r\le2P}a_r\chi(r)r^{-s},
\]
where the coefficients $a_r$ have a fixed divisor bound and are
independent of $\chi$.
For every $\eta>0$, uniformly in $t\in\mathbb R$,
\begin{equation}\label{raw:finite-dp-moment}
 \sum_{\chi\bmod q}|D_\chi(1/2+it)|^2
 \ll_\eta(q+P)P^\eta.
\end{equation}
For every $T\ge0$,
\begin{equation}\label{raw:dirichlet-L-moment}
 \sum_{\substack{\chi\bmod q\\\rho_\chi\ne1}}
 \int_{-T}^{T}|L(1/2+it,\rho_\chi)|^2\,\mathrm{d}t
 \ll_{\eta,c_0}(q(T+1))^{1+\eta}.
\end{equation}
Here $\rho_\chi\ne1$ means nonprincipal modulo $\ell$.
The constant in \eqref{raw:finite-dp-moment} also depends on the
fixed divisor bound.
\end{lemma}

\begin{proof}
Character orthogonality and Cauchy's inequality give
\begin{align*}
 \sum_{\chi\bmod q}|D_\chi(1/2+it)|^2
 &=\phi(q)\sum_{\substack{u\bmod q\\(u,q)=1}}
 \left|\sum_{\substack{P<r\le2P\\r\equiv u\bmod q}}
 \frac{a_r}{r^{1/2+it}}\right|^2\\
 &\le\phi(q)(1+P/q)\sum_{P<r\le2P}\frac{|a_r|^2}{r}
 \ll_\eta(q+P)P^\eta.
\end{align*}

For the integral bound, it suffices to treat $T\ge2$.
Montgomery's fourth moment bound \cite[Theorem~10.1]{Montgomery}
and Cauchy's inequality imply, for $f>1$,
\begin{align*}
 &\sum_{\psi\bmod f}^{*}\int_{-T}^{T}
       |L(1/2+it,\psi)|^2\,\mathrm{d}t\\
 &\quad\le(2T\phi(f))^{1/2}
 \left(\sum_{\psi\bmod f}^{*}\int_{-T}^{T}
       |L(1/2+it,\psi)|^4\,\mathrm{d}t\right)^{1/2}
 \ll\phi(f)T\bigl(\log(2fT)\bigr)^2,
\end{align*}
where the stars restrict the sums to primitive characters.
If $\rho\bmod\ell$ is induced by $\rho^*$ of conductor $f$, then
\[
 L(s,\rho)=L(s,\rho^*)
 \prod_{\substack{p\mid\ell\\p\nmid f}}(1-\rho^*(p)p^{-s}),
 \qquad
 \prod_{p\mid\ell}(1+p^{-1/2})^2\ll_\delta\ell^\delta.
\]
Lifting characters from $q$ to $\ell$ is injective, so
\[
 \#\{\chi\bmod q:\overline\chi^{\,3}\xi=\rho\}
 \le\#\{\chi\bmod q:\chi^3=1\}
 \le3^{\omega(q)}\ll_\delta q^\delta.
\]
Consequently, for $0<\delta<\eta/4$,
\begin{align*}
  \sum_{\substack{\chi\bmod q\\\rho_\chi\ne1}}
 \int_{-T}^{T}|L(1/2+it,\rho_\chi)|^2\,\mathrm{d}t
 &\ll_\delta q^\delta\ell^\delta T
       \bigl(\log(2\ell T)\bigr)^2\sum_{f\mid\ell}\phi(f)\\
 &
 =q^\delta\ell^{1+\delta}T\bigl(\log(2\ell T)\bigr)^2
 \ll_{\eta,c_0}(q(T+1))^{1+\eta},
\end{align*}
using $\ell\le c_0q$.
\end{proof}

\begin{lemma}[A cubic Mellin kernel]\label{lem:raw-cubic-mellin}
Let $H,P>0$, $\alpha\in\mathbb R$, and let $F$ be smooth and
supported on $u\asymp H$, $v\asymp P$ in the positive quadrant,
with bounded rescaled derivatives. Define
\[
 \mathcal H(s_1,s_2)=\int_0^\infty\!\int_0^\infty
 F(u,v)\mathrm{e}(-\alpha u^3/v)
 u^{s_1}v^{s_2}\,\frac{\mathrm{d}u}{u}\frac{\mathrm{d}v}{v}.
\]
For $s_j=1/2+it_j$ and every $\eta>0$,
\begin{equation}\label{raw:mellin-kernel}
 |\mathcal H(s_1,s_2)|\ll_{\eta}
 \frac{(HP)^{1/2}
       (1+|\alpha|H^3/P)^{1/2+\eta}}
 {(1+|t_1/3+t_2|)^2(1+|t_1|)^{1+\eta}}.
\end{equation}
The constant depends on the fixed support and finitely many
rescaled derivative bounds.
\end{lemma}

\begin{proof}
We use the argument of \cite[Appendix~A]{YoungDensity}; see also
\cite[Lemma~2]{BaierZhao}. Substitute
\[
 u=H\mathrm{e}^{(a+b)/3},\qquad v=P\mathrm{e}^{b},\qquad
 \Phi(a)=-2\pi\alpha H^3P^{-1}\mathrm{e}^{a}+t_1a/3.
\]
Then
\begin{align*}
 \mathcal H(s_1,s_2)
 =\frac{H^{s_1}P^{s_2}}3\int_{\mathbb R^2}
 &F(H\mathrm{e}^{(a+b)/3},P\mathrm{e}^{b})
       \mathrm{e}^{a/6+2b/3}\\
 &\times\exp\bigl(i\Phi(a)+i(t_1/3+t_2)b\bigr)
       \,\mathrm{d}a\,\mathrm{d}b.
\end{align*}
The amplitude has fixed compact support and bounded derivatives.
Two integrations by parts in $b$ give
$(1+|t_1/3+t_2|)^{-2}$, with the same bound for the required
derivatives in $a$. On the support,
\[
 |\Phi''(a)|=2\pi|\alpha|H^3P^{-1}\mathrm{e}^{a},\qquad
 |\Phi'(a)|\asymp|t_1|\quad
 \bigl(|t_1|>C(1+|\alpha|H^3/P)\bigr).
\]
The second derivative estimate, the trivial bound for
$|\alpha|H^3/P<1$, and integration by parts in the last range give
\[
 |\mathcal H(s_1,s_2)|
 \ll_J\frac{\sqrt{HP}}{(1+|t_1/3+t_2|)^2}
 \begin{cases}
 (1+|\alpha|H^3/P)^{-1/2},&|t_1|\le C(1+|\alpha|H^3/P),\\
 (1+|t_1|)^{-J},&|t_1|>C(1+|\alpha|H^3/P).
 \end{cases}
\]
Taking $J>1+\eta$ gives \eqref{raw:mellin-kernel}.
\end{proof}

For $c$ and $G$ as in Lemma~\ref{raw:periodic}, define
\[
 \widehat G_c(u,v)=\sum_{a,b\bmod c}G(a,b)\mathrm{e}_c(ua+vb),
 \qquad B_c(h,k,r)=c^{-2}\widehat G_c(h\bar r,k\bar r).
\]
Here $(r,c)=1$ and $\bar r$ is taken modulo $c$.
We write $\chi_r$ for the Jacobi character modulo $r$; in exponential
phases, bars denote inverses in the displayed modulus.
Parseval gives
\begin{equation}\label{raw:additive-parseval}
 \sum_{u,v\bmod c}|c^{-2}\widehat G_c(u,v)|^2
 =c^{-2}\sum_{a,b\bmod c}|G(a,b)|^2\le1.
\end{equation}

\begin{lemma}[A dyadic exponential sum]\label{lem:raw-fourier-block}
Let $H,K\ge1/2$ and $P\ge1$. Fix the signs of $h,k\ne0$, and
let $W(h,k,r)$ be smooth on $|h|\asymp H$, $|k|\asymp K$,
$r\asymp P$, with compact support and bounded rescaled derivatives.
Let $b'_r$ have a fixed divisor bound and be supported on squarefree
$r>1$ with $(r,c)=1$. For every $\eta>0$, the sum
\begin{equation}\label{raw:dyadic-sum}
 P^{-3/2}\sum_{k\asymp K}\sum_{h\asymp H}\sum_{\substack{r\asymp P\\(r,k)=1}}
 b'_r B_c(h,k,r)\chi_r(ck)
 \mathrm{e}_r(-\bar c h^3\bar k^2)W(h,k,r)
\end{equation}
has absolute value
\[
 \ll_{\eta,c_0}(cPHK)^\eta\left[
 \frac{\sqrt H}{P}K\sqrt{cK^2+P}
 \left(1+\frac{H^3}{cPK^2}\right)^{1/2}
 +\frac{H}{\sqrt{cP}}\right].
\]
The constant also depends on the fixed divisor bound and finitely
many rescaled derivative bounds for $W$.
\end{lemma}

\begin{proof}
Reciprocity gives
\begin{equation}\label{raw:reciprocity}
 \mathrm{e}_r(-\overline{ck^2}h^3)
 =\mathrm{e}_{ck^2}(h^3\bar r)
       \mathrm{e}\!\left(-\frac{h^3}{crk^2}\right).
\end{equation}
For fixed $k$, write
\[
 d=(h^3,ck^2),\qquad q=ck^2/d,\qquad
 d_0=\prod_p p^{\lceil v_p(d)/3\rceil}.
\]
The exact change of variables is
\[
 (h^3,ck^2)=d
 \quad\Longleftrightarrow\quad
 h=d_0u,\qquad (u,q)=(d_0^3/d,q)=1.
\]
With $\tau(\chi)=\sum_{x\bmod q}\chi(x)\mathrm{e}_q(x)$,
\begin{align}\label{raw:character-expansion}
 \mathrm{e}_{ck^2}(h^3\bar r)
 &=\mathrm{e}_q((d_0^3/d)u^3\bar r)\notag\\
 &=\frac1{\phi(q)}\sum_{\chi\bmod q}\tau(\chi)
       \overline\chi(d_0^3/d)\overline\chi^{\,3}(u)\chi(r).
\end{align}
After separating signs and the classes at $2$, quadratic reciprocity
makes $\chi_r(ck)$ a bounded factor depending on $r$ and independent of $\chi$.

To separate the periodic factor, write
\[
 c'=c/(c,d_0),\qquad e=(u,c'),\qquad u=ez,\qquad (z,c'/e)=1.
\]
On these unit groups, multiplicative Fourier inversion gives
\[
 B_c(d_0ez,k,r)
 =\sum_{\xi\bmod c'/e}\sum_{\psi\bmod c}
       a_{\xi,\psi}\xi(z)\psi(r).
\]
For fixed $r$, the $z$ map in $\widehat G_c$ is injective; the map
$r\mapsto k\bar r\bmod c$ has fibers of size at most $(k,c)$.
Thus Parseval and \eqref{raw:additive-parseval} give
\begin{align}\label{raw:fourier-l1}
 \sum_{\xi,\psi}|a_{\xi,\psi}|
 &\le\left(\phi(c'/e)\phi(c)
       \sum_{\xi,\psi}|a_{\xi,\psi}|^2\right)^{1/2}\notag\\
 &=\left(\sum_{\substack{z\bmod c'/e\\(z,c'/e)=1}}
       \sum_{\substack{r\bmod c\\(r,c)=1}}
       |B_c(d_0ez,k,r)|^2\right)^{1/2}
 \le\sqrt{(k,c)}.
\end{align}
The terms with $(e,q)>1$ vanish. The remaining character and modulus are
\[
 \rho_\chi=\overline\chi^{\,3}\xi,\qquad
 \ell=\operatorname{lcm}(q,c'/e).
\]
Since $c_1$ is squarefree,
\[
 p>3,\ p\mid c'\quad\Longrightarrow\quad
 p\nmid d_0\quad\Longrightarrow\quad p\nmid d,\ p\mid q.
\]
Consequently
\begin{equation}\label{raw:true-modulus}
 \frac{\ell}{q}=\frac{c'/e}{(q,c'/e)}\mid c_0,
 \qquad \ell\le c_0q.
\end{equation}

We first estimate the contribution with $\rho_\chi\ne1$.
Fix $k,d,e,\xi,\psi$ and take $0<\delta<\eta/100$.
Absorb the condition $(r,k)=1$ and these bounded factors into the coefficients
of $D_\chi$; they remain independent of $\chi$ and retain their
divisor bound.
By \eqref{raw:finite-dp-moment},
\[
 \sum_{\chi\bmod q}|D_\chi(1/2+it_2)|^2
 \ll_\delta(q+P)P^{2\delta}.
\]
By \eqref{raw:dirichlet-L-moment} and Cauchy's inequality,
\begin{align*}
 &\int_{\mathbb R}
 \frac{\left(\sum_{\rho_\chi\ne1}
       |L(1/2+it,\rho_\chi)|^2\right)^{1/2}}
      {(1+|t|)^{1+2\delta}}\,\mathrm{d}t\\
 &\quad\ll_{\delta,c_0}
 \sum_{j\ge0}2^{-j(1+2\delta)}2^{j/2}(q2^j)^{1/2+\delta}
 =q^{1/2+\delta}\sum_{j\ge0}2^{-j\delta}
 \ll_{\delta,c_0}q^{1/2+\delta}.
\end{align*}
Here $j=0$ also covers $|t|\le2$.

Mellin inversion produces
$L(s_1,\rho_\chi)D_\chi(s_2)\mathcal H(s_1,s_2)$.
For $\rho_\chi\ne1$, the $s_1$ line moves to $1/2$ without a pole.
Apply Lemma~\ref{lem:raw-cubic-mellin} at the scales
$H/(d_0e)$ and $P$, with $\alpha=\pm(d_0e)^3/(ck^2)$.
Since
\[
 \frac{|\tau(\chi)|}{\phi(q)}\ll_\delta q^{-1/2+\delta},\qquad
 \int_{\mathbb R}(1+|t_1/3+t_2|)^{-2}\,\mathrm{d}t_2\ll1,
\]
Cauchy's inequality over $\chi$ bounds this contribution by
\begin{align}\label{raw:one-k-generic}
 &\ll_{\delta,c_0}P^{-3/2}q^{-1/2+\delta}
 \left(\frac{HP}{d_0e}\right)^{1/2}(q+P)^{1/2}P^\delta
 \left(1+\frac{H^3}{cPk^2}\right)^{1/2+2\delta}
 q^{1/2+\delta}\notag\\
 &\ll_{\eta,c_0}(cPHK)^{\eta/2}
 \frac{\sqrt H}{P}\sqrt{q+P}
 \left(1+\frac{H^3}{cPK^2}\right)^{1/2},
\end{align}
using $q\le ck^2$, $|k|\asymp K$, and $d_0e\ge1$.
The divisor sums in $d,e$ cost $(cK)^\delta$, and
\[
 \sum_{k\asymp K}\sqrt{(k,c)}
 \le\sum_{\substack{a\mid c\\a\le2K}}\sqrt a
       \sum_{\substack{k\asymp K\\a\mid k}}1
 \ll K\sum_{a\mid c}a^{-1/2}\ll_\delta Kc^\delta.
\]
Together with \eqref{raw:fourier-l1} and \eqref{raw:one-k-generic},
this gives the nonprincipal contribution
\begin{equation}\label{raw:generic-block}
 \ll_\eta(cPHK)^\eta\frac{\sqrt H}{P}K\sqrt{cK^2+P}
       \left(1+\frac{H^3}{cPK^2}\right)^{1/2}.
\end{equation}

It remains to treat $\rho_\chi=1$.
Let $f$ be the conductor of $\chi$.
For $p>3$, cubing is bijective on the wild character group, so
$\chi_p^3=\xi_p$ implies $v_p(f)\le1$.
If $\chi^*$ induces $\chi$, then
\begin{equation}\label{raw:imprimitive-gauss}
 \tau(\chi)=\mu(q/f)\chi^*(q/f)\tau(\chi^*).
\end{equation}
Hence, for $p>3$,
\[
 \tau(\chi)\ne0
 \quad\Longrightarrow\quad
 \mu(q/f)\ne0,\ (q/f,f)=1
 \quad\Longrightarrow\quad v_p(q)\le1.
\]
For $a=v_p(k)$ and $b=v_p(c)\in\{0,1\}$, the least possible
exponent of $p$ in $d_0\sqrt q$ is
\[
 \min_{\substack{w=0,1\\w\le2a+b}}
       \left(\left\lceil\frac{2a+b-w}{3}\right\rceil+\frac w2\right).
\]
Its values are
\begin{equation}\label{raw:local-denominator-table}
 \begin{array}{c|ccc}
 &a=3j&a=3j+1&a=3j+2\\\hline
 b=0&2j&2j+1&2j+3/2\\
 b=1&2j+1/2&2j+1&2j+2.
 \end{array}
\end{equation}
Including $\sqrt{(k,c)}$ and the Rankin weight $k^{-\delta}$,
the local sums are
\[
 \begin{cases}
 \displaystyle
 \frac{1+p^{-1-\delta}+p^{-3/2-2\delta}}{1-p^{-2-3\delta}}
 =1+O(p^{-1-\delta}),&p\nmid c,\\[6pt]
 \displaystyle
 p^{-1/2}+\frac{p^{-1/2-\delta}+p^{-3/2-2\delta}+p^{-2-3\delta}}
                    {1-p^{-2-3\delta}}
 \ll p^{-1/2},&p\mid c_1.
 \end{cases}
\]
At $p=2,3$, use
\[
 \left\lceil\frac{2a+b-w}{3}\right\rceil+\frac w2
 \ge\frac{2a+b}{3},\qquad
 \sum_{a\ge0}p^{-(2/3+\delta)a}\ll1;
\]
the factors involving $b=v_p(c_0)$ enter the constant.
Divisor counts, character multiplicities, and $q/\phi(q)$ cost
$(cK)^\delta$. Uniformly in $\xi$, Rankin's bound therefore gives
\begin{align}\label{raw:principal-denominators}
 &\sum_{k\asymp K}\sqrt{(k,c)}\sum_{d\mid ck^2}
   \sum_{\substack{\chi\bmod q\\\rho_\chi=1}}
       \frac{|\tau(\chi)|}{\phi(q)d_0}\notag\\
 &\quad\ll_{\delta,c_0}(cK)^\delta(2K)^\delta
   \prod_{\substack{p>3\\p\nmid c}}(1+O(p^{-1-\delta}))
   \prod_{p\mid c_1}Cp^{-1/2}\notag\\
 &\quad\ll_{\delta,c_0}c^{-1/2}(cK)^{2\delta}
 \ll_{\eta,c_0}c^{-1/2}(cK)^\eta.
\end{align}
The absolute $h,r$ sums contribute $H/\sqrt P$, so the
principal contribution is
\begin{equation}\label{raw:principal-block}
 \ll_\eta(cPHK)^\eta c^{-1/2}H/\sqrt P.
\end{equation}
Combining \eqref{raw:generic-block} and \eqref{raw:principal-block}
proves the lemma.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{raw:periodic}]
We use the Fourier calculation of Young \cite[Section~5.2]{YoungDensity}
and Baier--Zhao \cite[Sections~2 and~6]{BaierZhao}, with the
additional period $c$ retained.
Let $\tau_r$ be the Gauss sum of $\chi_r$.
Summing first over $b$ and then over $a$ in
\eqref{raw:local-trace}, and applying the Chinese remainder theorem,
gives
\begin{align}\label{raw:finite-transform}
 &\sum_{a,b\bmod cr}G(a,b)\lambda_{a,b}(r)\mathrm{e}_{cr}(ha+kb)\notag\\
 &\qquad=
 \widehat G_c(h\bar r,k\bar r)\,
 \mu(r)\sqrt r\,\tau_r\chi_r(ck)
 \mathrm{e}_r(-\bar c\,h^3\bar k^2),\qquad (k,r)=1.
\end{align}
The transform vanishes if $(k,r)>1$. With
\[
 \widehat w(u,v)=\int_{\mathbb R^2}w(x,y)\mathrm{e}(-ux-vy)
                          \,\mathrm{d}x\,\mathrm{d}y,
\]
Poisson summation and \eqref{raw:finite-transform} give
\begin{align}\label{raw:poisson-normalization}
 \mathcal A_c
 &=\sum_{r\asymp P}\frac{b_r\mu(r)\tau_r}{r^2}
   \sum_{\substack{h,k\in\mathbb Z\\(k,r)=1}}
   B_c(h,k,r)\chi_r(ck)\mathrm{e}_r(-\bar c h^3\bar k^2)\notag\\
 &\qquad{}\times
   \widehat w\!\left(\frac{Ah}{cr},\frac{Bk}{cr}\right).
\end{align}
Here $(cr)^{-2}r^{-1/2}\sqrt r\,\tau_r=c^{-2}\tau_r/r^2$,
and $|\mu(r)\tau_r/r^2|=r^{-3/2}$.
After dyadic subdivision of $h,k,r$, the terms with $h,k\ne0$
have the form \eqref{raw:dyadic-sum}.
Signs of $h,k$ are treated separately, and the factor
$\mu(r)\tau_r/\sqrt r$, of absolute value one, is in $b'_r$.

The weight is $(P/r)^{3/2}\widehat w(Ah/(cr),Bk/(cr))$ times
smooth dyadic cutoffs. For fixed nonnegative $i,j,m$ and every $J$,
\begin{equation}\label{raw:essential-lengths}
 |(H\partial_h)^i(K\partial_k)^j(P\partial_r)^mW|
 \ll_{i,j,m,J}\left(1+\frac{AH}{cP}+\frac{BK}{cP}\right)^{-J}.
\end{equation}
The restriction on $r$ and the condition $(r,k)=1$ remain in the coefficients.
The first term in Lemma~\ref{lem:raw-fourier-block} is bounded by
the sum of
\begin{equation}\label{raw:four-monomials}
 \frac{\sqrt c\sqrt H K^2}{P},\qquad
 \frac{\sqrt H K}{\sqrt P},\qquad
 \frac{H^2K}{P^{3/2}},\qquad
 \frac{H^2}{\sqrt c P}.
\end{equation}
For every $\delta>0$, fixed $\alpha,\beta\ge0$, and sufficiently large $J$,
\begin{align*}
 &\sum_{\substack{H,K\ge1/2\\H,K\ {\rm dyadic}}}
 (cPHK)^\delta H^\alpha K^\beta
 \left(1+\frac{AH}{cP}+\frac{BK}{cP}\right)^{-J}
 \ll_\delta(cP)^{3\delta}
       \left(\frac{cP}{A}\right)^\alpha
       \left(\frac{cP}{B}\right)^\beta.
\end{align*}
This holds also when either effective length is less than one.
Take $3\delta<\eta$ and apply it to \eqref{raw:four-monomials}
and the principal term. Substitution gives
\begin{align*}
 \frac{\sqrt c\sqrt{cP/A}(cP/B)^2}{P}
 &=\frac{c^3P^{3/2}}{\sqrt A B^2},&
 \frac{\sqrt{cP/A}(cP/B)}{\sqrt P}
 &=\frac{c^{3/2}P}{\sqrt A B},\\
 \frac{(cP/A)^2(cP/B)}{P^{3/2}}
 &=\frac{c^3P^{3/2}}{A^2B},&
 \frac{(cP/A)^2}{\sqrt c P}
 &=\frac{c^{3/2}P}{A^2},\\
 \frac{cP/A}{\sqrt{cP}}
 &=\frac{\sqrt c\sqrt P}{A}.
\end{align*}
The axis $k=0$ vanishes since $(0,r)>1$. For $h=0$, use
$|B_c|\le1$ in \eqref{raw:poisson-normalization}:
\begin{equation}\label{raw:h-zero}
 \ll_\delta P^{-1/2+\delta}
 \sum_{k\ne0}\left(1+\frac{B|k|}{cP}\right)^{-2}
 \ll_\delta P^{-1/2+\delta}\frac{cP}{B}
 =\frac{cP^{1/2+\delta}}{B}.
\end{equation}
These six terms give \eqref{raw:periodic-bound}.
\end{proof}

\subsection{The second moment of short Dirichlet polynomials}\label{sec:polynomial-moments}
The following estimate controls the short dual sums in both bounds.

\begin{lemma}\label{log:short-second}
Let $Y,M\ge2$, and let $a_n$ be arbitrary complex coefficients with
$|a_n|\le1$, independent of the model. Then, for every $\eta>0$,
\begin{align}\label{log:short-second-bound}
 &\sum_{a,b}w_Y(a,b)
 \left|\sum_{n\le M}\frac{a_n\lambda^0_{a,b}(n)}{\sqrt n}\right|^2
 \notag\\
 &\quad\ll_{\eta,w}Y^{5/6}\left\{
 \log(2M)+(YM)^\eta
 \left(MY^{-1/3}+M^2Y^{-2/3}+M^3Y^{-7/6}\right)\right\}.
\end{align}
\end{lemma}

\begin{proof}
Write $A\asymp Y^{1/3}$ and $B\asymp Y^{1/2}$ for the scales of $w_Y$.
Expand
\[
 \left|\sum_{n\le M}\frac{a_n\lambda^0_{a,b}(n)}{\sqrt n}\right|^2
 =\sum_{m,n\le M}\frac{a_m\overline{a_n}}{\sqrt{mn}}
       \lambda^0_{a,b}(m)\lambda^0_{a,b}(n)
\]
and separate the complete averages from the completion errors.
For $p>3$, write
$\langle f\rangle_p=p^{-2}\sum_{a,b\bmod p}f(a,b)$.
The change $(a,b)\mapsto(u^2a,u^3b)$, with $u$ a nonsquare modulo $p$,
gives
\[
 \langle\lambda(p^i)\lambda(p^j)\rangle_p
 =(-1)^{i+j}\langle\lambda(p^i)\lambda(p^j)\rangle_p=0
 \qquad(i+j\text{ odd}).
\]
For the quadratic term, \eqref{raw:local-trace} gives
\begin{align*}
 \sum_{a,b\bmod p}\lambda_{a,b}(p)^2
 &=\frac1p\sum_{x,y\bmod p}\sum_{a,b\bmod p}
 \left(\frac{x^3+ax+b}{p}\right)
 \left(\frac{y^3+ay+b}{p}\right)\\
 &=p(p-1).
\end{align*}
The inner sum is zero for $x\ne y$, since the two linear forms in
$a,b$ are independent; for $x=y$ it is $p(p-1)$.
There are $p^2-p$ good residue pairs, so
\eqref{eq:formal-local-factor} yields
\[
 \langle\lambda(p)^2\rangle_p=1-p^{-1},\qquad
 \langle\lambda(p^2)\rangle_p
 =\langle\lambda(p)^2-\mathbf1_{p\nmid\Delta}\rangle_p=0.
\]
Consequently $|\lambda(p^j)|\le j+1$ implies
\begin{equation}\label{log:local-second}
 \sum_{i,j\ge0}
 \frac{|\langle\lambda(p^i)\lambda(p^j)\rangle_p|}{p^{(i+j)/2}}
 =1+\frac{1-p^{-1}}p+O(p^{-2})
 =1+\frac1p+O(p^{-2}).
\end{equation}
The analogous double series at 2 and 3 converge absolutely, including
$\kappa$. By the Chinese remainder theorem and $|a_m\overline{a_n}|\le1$,
the normalized complete mean is at most
\[
 \ll_w\prod_{5\le p\le M}(1+p^{-1}+O(p^{-2}))\ll_w\log(2M).
\]

For the completion errors, write $mn=k_0sr$, where $k_0$ is supported
on $2,3$, $s$ is powerful and prime to $6$, and $r$ is squarefree
and prime to $6s$. Here powerful means that $p\mid s$ implies
$p^2\mid s$. Fix a factorization $m_0n_0=k_0s$; there are
$\tau(k_0s)$ choices. Since $\kappa^2=\kappa$, the corresponding
local factors have period $c=c_0\rad(s)$ and a divisor bound.
Every prime in $r$ occurs in exactly one of $m,n$, leaving
$\lambda_{a,b}(r)$ with coefficient
\[
 b_r=\sum_{\substack{uv=r\\(u,v)=1}}
       \mathbf1_{m_0u\le M}\mathbf1_{n_0v\le M}
       a_{m_0u}\overline{a_{n_0v}},\qquad |b_r|\le\tau(r).
\]
These coefficients are independent of the model and retain both
cutoffs. Thus Lemma~\ref{raw:periodic} applies with
$P\le M^2/(k_0s)$ when $r>1$; its complete mean is zero.
The required sums over powerful $s$ prime to $6$ are
\begin{equation}\label{raw:powerful-series}
 \begin{gathered}
 \sum_s\frac{\rad(s)^{3/2}}{s^{3/2}}
  +\sum_s\frac{\rad(s)^{1/2}}s<\infty,\\
 \sum_{s\le Z}\left(\frac{\rad(s)^3}{s^2}
                    +\frac{\rad(s)}s\right)\ll_\eta Z^\eta.
 \end{gathered}
\end{equation}
The first two Euler products have local factors $1+O(p^{-3/2})$.
Multiplying the last two summands by $s^{-\eta}$ gives local
factors $1+O_\eta(p^{-1-2\eta})$, so Rankin's bound proves the
second line. Fixed divisor factors are absorbed by a smaller
initial $\eta$, and the $k_0$ sums converge geometrically.
Substituting $P\le M^2/(k_0s)$ into Lemma~\ref{raw:periodic}
therefore bounds the normalized error from $r>1$ by
\[
 \ll_{\eta,w}(YM)^\eta
 \left(MY^{-1/3}+M^2Y^{-2/3}+M^3Y^{-7/6}\right).
\]

When $r=1$, elementary completion has normalized error
$O(c/A+c/B+c^2/(AB))$, apart from fixed divisor factors.
Every powerful integer is $u^2v^3$ with $v$ squarefree, so
\[
 \#\{s\le Z:s\text{ powerful}\}
 \le\sum_{v\le Z^{1/3}}(Z/v^3)^{1/2}\ll\sqrt Z.
\]
Together with $\rad(s)\le\sqrt s$, this gives
\[
 \sum_{\substack{s\le M^2\\s\text{ powerful}}}
       \frac{\rad(s)}{\sqrt s}\ll M,\qquad
 \sum_{\substack{s\le M^2\\s\text{ powerful}}}
       \frac{\rad(s)^2}{\sqrt s}\ll M^2.
\]
After summing $k_0$, the remaining normalized error is
\[
 \ll_{\eta,w}(YM)^\eta
 \left(\frac M A+\frac M B+\frac{M^2}{AB}\right),
\]
which is absorbed by the preceding bound. Multiplication by
$AB\asymp Y^{5/6}$ and addition of the complete mean prove
\eqref{log:short-second-bound}.
\end{proof}

\subsection{The positive mean of the long sum}\label{lf:section}

Taking the length slightly beyond $Y^{2/3}$ makes the dual sum
short enough for the average over twists. We use the coefficients
and period $c_0$ from Section~\ref{sec:formal-coefficients},
retaining uniformity in the twisting prime.

Let $w\in C_c^\infty(\mathbb R^2)$ be nonnegative and not identically
zero. Set $A\asymp Y^{1/3}$, $B\asymp Y^{1/2}$ with fixed positive
constants, and write $w_Y(a,b)=w(a/A,b/B)$.

\begin{lemma}\label{lf:main}
Let $U=Y^{2/3+1/1000}$.
For a prime $d\equiv1\pmod {24}$, let $\chi_d$ be the quadratic
character of conductor $d$. Uniformly in $d$,
\begin{align}\label{lf:twisted-mean}
 &\frac1{AB}\sum_{a,b}w_Y(a,b)\kappa(a,b)
       \mathbf1_{d\nmid\Delta(a,b)}
       \sum_{n\ge1}\frac{\lambda_{a,b}(n)\chi_d(n)}{\sqrt n}
                    \mathrm{e}^{-2\pi n/U}\notag\\
 &\hspace{35mm}=C_w(d)+O_w\left(d^{100}Y^{-1/10000}\right).
\end{align}
The constant is positive and satisfies
\begin{equation}\label{lf:constant}
 C_w(d)=C_w\bigl(1+O(d^{-1})\bigr),\qquad C_w>0.
\end{equation}
The untwisted formula also holds, with $\chi_d$ and the good reduction
indicator omitted and $C_w(d)$ replaced by $C_w$; singular integer
models are omitted in this version.
\end{lemma}

\subsubsection{The Fourier reduction and a preliminary bound}

Let $c=c_0c_1$, where $c_1$ is squarefree and prime to $6$. Let $G$ have
period $c$ in both variables and $|G|\le1$. For $b_r$ with a fixed divisor bound,
supported on squarefree $r>1$, $(r,c)=1$, $r\asymp P$, consider
\begin{equation}\label{lf:average}
 \mathcal A_c(P)=\frac1{AB}\sum_{a,b}G(a,b)w_Y(a,b)
          \sum_{r\asymp P}\frac{b_r\lambda_{a,b}(r)}{\sqrt r}.
\end{equation}
Poisson summation, as in \eqref{raw:poisson-normalization}, gives
the dyadic sums
\begin{equation}\label{lf:block}
 P^{-3/2}\sum_{k\asymp K}\sum_{h\asymp H}\sum_{\substack{r\asymp P\\(r,k)=1}}
       a_r B_c(h,k,r)\chi_r(ck)
       \mathrm{e}_r(-\bar c h^3\bar k^2)W(h,k,r),
\end{equation}
with $B_c,W$ as in \eqref{raw:dyadic-sum} and $a_r$ denoting its
arithmetic coefficient. By \eqref{raw:essential-lengths}, the weights decay as
\begin{equation}\label{lf:lengths}
 \left(1+\frac{AH}{cP}+\frac{BK}{cP}\right)^{-j}
 \qquad\text{for every fixed }j\ge1.
\end{equation}
Apply reciprocity \eqref{raw:reciprocity} and define
\begin{equation}\label{lf:gcd-data}
 g=(h^3,ck^2),\quad q=ck^2/g,\quad
 g_0=\prod_p p^{\lceil v_p(g)/3\rceil},\quad h=g_0u.
\end{equation}
The gcd condition gives $(u,q)=(g_0^3/g,q)=1$, and the first
exponential has the character expansion
\begin{equation}\label{lf:characters}
 \frac1{\phi(q)}\sum_{\chi\bmod q}\tau(\chi)
       \overline\chi(g_0^3/g)\overline\chi^{\,3}(u)\chi(r).
\end{equation}
A period of $B_c(g_0u,k,r)$ in $u$ is $c'=c/(c,g_0)$.
Write $u=ez$, where $e=(u,c')$. For fixed $e$, expand the periodic
factor in multiplicative characters $(\xi,\psi)$ on the unit residue
classes modulo $c'/e$ and $c$, respectively.
The terms with $(e,q)>1$ vanish. The character in $z$ is
$\rho_\chi=\overline\chi^{\,3}\xi$, of modulus
$\ell=\operatorname{lcm}(q,c'/e)\le c_0q$ by
\eqref{raw:true-modulus}.

Lemma~\ref{raw:periodic}, with $A\asymp Y^{1/3}$ and
$B\asymp Y^{1/2}$, gives
\begin{align}\label{lf:fallback}
 |\mathcal A_c(P)|\ll_\eta(cYP)^\eta\bigl[
 &c^{3/2}Y^{-2/3}P+c^{1/2}Y^{-1/3}P^{1/2}
 +cY^{-1/2}P^{1/2}\notag\\
 &+c^3Y^{-7/6}P^{3/2}\bigr].
\end{align}
The moment estimates of Lemma~\ref{lem:raw-character-moments} give
\[
 \sum_{\chi\bmod q}|D_\chi(1/2+it)|^2\ll_\eta(q+P)P^\eta.
\]
For the principal character $\mathbf1_\ell$, the classical second
moment of $\zeta$ \cite{Montgomery} gives
\[
 L(s,\mathbf1_\ell)=\zeta(s)\prod_{p\mid\ell}(1-p^{-s}),\qquad
 \int_{-T}^{T}|L(1/2+it,\mathbf1_\ell)|^2\,\mathrm{d}t
 \ll_\eta\ell^\eta(T+1)\log(2T+2).
\]
Including its at most $3^{\omega(q)}$ preimages therefore gives
\begin{equation}\label{lf:L-moment}
 \sum_{\chi\bmod q}\int_{-T}^T
     |L(1/2+it,\rho_\chi)|^2\,\mathrm{d}t
       \ll_{\eta,c_0}(q(T+1))^{1+\eta}.
\end{equation}
The cubic Mellin estimate \eqref{raw:mellin-kernel}, originating in
\cite[Appendix~A]{YoungDensity}, then bounds the sum on the
critical line by
\begin{equation}\label{lf:old-critical-block}
 (cPHK)^\eta\frac{\sqrt H}{P}K\sqrt{cK^2+P}
       \left(1+\frac{H^3}{cPK^2}\right)^{1/2},
\end{equation}
as in \eqref{raw:generic-block}. The residues and the terms with $hk=0$ are bounded by
\eqref{raw:principal-denominators}--\eqref{raw:h-zero}.

Retaining the factor $g_0^{-1/2}$ from $h=g_0ez$ on the critical
line, the contribution from $g_0>J$ is
\begin{equation}\label{lf:large-g}
 (cYP)^\eta J^{-1/2}
       [c^{3/2}Y^{-2/3}P+c^3Y^{-7/6}P^{3/2}].
\end{equation}
\subsubsection{Applying the hybrid large sieve}

Motivated by the gcd splitting proposed by Baier and Zhao
\cite[Section~12]{BaierZhao}, we use \eqref{lf:large-g} for $g_0>J$.
For $g_0\le J$, we average the Dirichlet polynomials in $r$ over
$k$ and the characters.

The primitive multiplicative large sieve \cite[Lemma~3]{Gallagher}
states that, on any interval of $N$ consecutive integers,
\begin{equation}\label{lf:ordinary-LS}
 \sum_{f\le Q}\sum_{\omega\bmod f}^{*}
       \left|\sum_n b_n\omega(n)\right|^2
       \ll(Q^2+N)\sum_n|b_n|^2.
\end{equation}
Its hybrid form \cite[Theorem~3]{Gallagher} gives
\begin{equation}\label{lf:hybrid-LS}
 \sum_{f\le Q}\sum_{\omega\bmod f}^{*}\int_{-T}^{T}
       \left|\sum_{r\asymp P}a_r\omega(r)r^{-1/2-it}\right|^2\,\mathrm{d}t
       \ll_\eta(Q^2T+P)(QTP)^\eta,\qquad Q,T\ge1.
\end{equation}
Here the coefficient norm satisfies
$\sum_{r\asymp P}|a_r|^2/r\ll_\eta P^\eta$ by the divisor bound.
Vertical translation of the integration interval only multiplies
the coefficients by unimodular factors.

Fix $g,e,\xi,\psi$ in \eqref{lf:gcd-data}--\eqref{lf:characters}.
After quadratic reciprocity, the character in $r$ is $\chi$ times
characters modulo $c$ and the quadratic character associated with $ck$.
If the local modulus and conductor of $\chi_p$ are $p^a$ and $p^b$,
the Gauss sum formula \eqref{raw:imprimitive-gauss} gives
\[
 \tau(\chi_p)\ne0
 \quad\Longrightarrow\quad a=b\ \text{or}\ (a,b)=(1,0).
\]
For $p>3$ the additional characters have conductor exponent at most
one, so they preserve every conductor exponent at least two. In particular,
\[
 p\nmid cg,\quad p\mid k
 \quad\Longrightarrow\quad v_p(q)=2v_p(k)\ge2.
\]
Thus only primes dividing $cg$ can change the conductor, apart from
bounded factors at $2,3$. The conductor $f$ of the primitive character in $r$ satisfies
\begin{equation}\label{lf:conductor-fiber}
 f/q=a/b,\qquad a,b\mid C_0\rad(cg),\qquad f\ll cK^2.
\end{equation}
Here $C_0$ is a fixed positive integer depending only on $c_0$.
For fixed $f,a,b$, the identity
\[
 k^2=\frac{gfb}{ca}
\]
determines $k$ once its sign is fixed. The primitive character and
the known twist then determine $\chi$. The choices of $a,b$ and the
coprimality conditions at primes dividing $cg$ cost $O_\eta((cg)^\eta)$;
the latter are retained by splitting into fixed coefficient sequences.
We may therefore apply \eqref{lf:hybrid-LS} jointly over $k,\chi$,
with $Q\ll cK^2$.

Since $h=g_0ez$, the cubic phase coefficient has absolute value
$(g_0e)^3/(ck^2)$. Thus
\begin{equation}\label{lf:phase-size}
 |z|\asymp\frac{H}{g_0e},\qquad
 \frac{|\alpha|}{P}\left(\frac{H}{g_0e}\right)^3
 =\frac{H^3}{cPk^2}\asymp\frac{H^3}{cPK^2}.
\end{equation}
The proof of \eqref{raw:mellin-kernel}, with arbitrarily many
integrations in its $b$ variable, gives arbitrary decay in
$t_1/3+t_2$. After extracting this decay, the double Mellin kernel
on the critical line is bounded by
\[
 \sqrt{\frac{HP}{g_0e}}\begin{cases}
 O\!\left((1+H^3/(cPK^2))^{-1/2}\right),
   &|t_1|\le C(1+H^3/(cPK^2)),\\
 O_j(T^{-j}),&|t_1|\asymp T>C(1+H^3/(cPK^2)),
 \end{cases}
\]
where $C$ depends only on the fixed support and $j$ can be any
fixed positive integer.

Shift the $z$ Mellin line to $1/2$, retaining the residues from principal characters
for Section~\ref{sec:principal-residues}. On the main range, take
$T\asymp1+H^3/(cPK^2)$ and fix $t_1/3+t_2$. Since
$q\asymp cK^2/g$, equations \eqref{lf:L-moment} and
\eqref{lf:hybrid-LS} give respectively
\[
 O\!\left((cK^3T/g)^{1+\eta}\right),\qquad
 O\!\left((c^2K^4T+P)(cgPHK)^\eta\right)
\]
for the two moments. The factor $|\tau(\chi)|/\phi(q)$ is
$O((cK^2/g)^{-1/2+\eta})$. Cauchy's inequality in $k,\chi,t_1$
therefore gives, before summing over $\xi,\psi$,
\[
 \begin{aligned}
 &\frac{\sqrt{HP/(g_0e)}}{P^{3/2}}
 \sqrt{\frac{g}{cK^2T}}\sqrt{\frac{cK^3T}{g}}
 \sqrt{c^2K^4T+P}\\
 &\qquad=\frac{\sqrt{HK}}{P\sqrt{g_0e}}\sqrt{c^2K^4T+P},
 \end{aligned}
\]
up to an arbitrarily small power of the parameters.
There are at most $c^2$ pairs $(\xi,\psi)$. Using $e\ge1$ gives
\begin{equation}\label{lf:joint-block}
 \ll_\eta(cgPHK)^\eta c^2
       \frac{\sqrt{HK}}{P\sqrt{g_0}}
       \sqrt{c^2K^4\left(1+\frac{H^3}{cPK^2}\right)+P}.
\end{equation}
For fixed $t_1/3+t_2$, absorb $r^{-i(t_1/3+t_2)}$ into the
common coefficients $a_r$. The integral in $t_1/3+t_2$ converges
absolutely. For
$|t_1|\asymp T>C(1+H^3/(cPK^2))$, the same Cauchy argument gives a factor
$T^{1/2-j}(c^2K^4T+P)^{1/2}$; choosing $j$ large and summing
dyadically bounds it by the main range.

For each $g_0$, the exponent of any prime in $g$ is one of
$3v_p(g_0)-2,3v_p(g_0)-1,3v_p(g_0)$. Therefore
\begin{equation}\label{lf:g-sum}
 \sum_{g:g_0\le J}g_0^{-1/2}\ll_\eta J^{1/2+\eta}.
\end{equation}
The factor in \eqref{lf:joint-block} apart from $g_0^{-1/2}$ and
the small power is at most
\[
 \frac{c^3\sqrt H K^{5/2}}P
 +\frac{c^{5/2}H^2K^{3/2}}{P^{3/2}}
 +\frac{c^2\sqrt{HK}}{\sqrt P}.
\]
Summing over dyadic $H,K$ using the decay in \eqref{lf:lengths}
replaces $H,K$ in these bounds by $cP/A,cP/B$, respectively,
even when either length is below one. The three terms become
\[
 c^6P^2\left(\frac1{A^{1/2}B^{5/2}}+
                   \frac1{A^2B^{3/2}}\right)
 +\frac{c^3P^{1/2}}{\sqrt{AB}}
 \ll c^7P^2Y^{-17/12}+c^3P^{1/2}Y^{-5/12}.
\]
Summing $g$ by \eqref{lf:g-sum} gives
\begin{equation}\label{lf:small-g}
 (cYP)^\eta J^{1/2}
       [c^7P^2Y^{-17/12}+c^3P^{1/2}Y^{-5/12}]
\end{equation}
for $g_0\le J$.

\subsubsection{Residues from principal characters}\label{sec:principal-residues}

Fix $\xi$ and $\psi$. At $p>3$, the relation
$\overline\chi^{\,3}\xi=1$ implies that the conductor of $\chi$ is
at most $p$; cubing is an automorphism on the wild $p$-part.
The imprimitive Gauss sum formula then forces $v_p(q)\le1$.
At $2,3$ the conductor exponents are bounded in terms of $c_0$.
Let $\omega$ denote the primitive character inducing the character in $r$.
Outside primes dividing $c$, the primitive character inducing
$\omega^3$ is the quadratic character associated with $k$.
Consequently a fixed $\omega$ determines the squarefree part of $k$
outside $c$. The remaining possibilities divide $\rad(c)$.
Also the conductor of $\omega$ is $O(c\rad(k))\ll cK$.

Define the multiplicative weight $f$ by
\begin{equation}\label{lf:denominator-weight}
 f(p^{3a})=p^{-2a},\qquad
 f(p^{3a+1})=p^{-2a-1},\qquad
 f(p^{3a+2})=p^{-2a-3/2}.
\end{equation}
The factor $|\tau(\chi)|/(\phi(q)g_0)$ is bounded by
$(cK)^\eta f(k)$ after summing over the alternatives, whose number
satisfies a divisor bound.
At $p\mid c_1$, the corresponding exponents are
$2a+1/2,2a+1,2a+2$, all at least the denominator exponents in
\eqref{lf:denominator-weight}. Fixed factors at 2 and 3 are harmless.
Rankin's bound gives $\sum_{k\asymp K}f(k)\ll_\eta K^\eta$.

To sum the weights over the triples $(k,g,\chi)$ inducing a fixed
$\omega$, write $k=t l^2$ with
$t$ squarefree.
For every $\eta>0$, the local sums are
\[
 \sum_{a\ge0}f(p^{2a})p^{a(1/2-\eta)}
 =\frac{1+p^{-1-\eta}+p^{-2-2\eta}}{1-p^{-5/2-3\eta}},
\]
and
\[
 \sum_{a\ge0}f(p^{2a+1})p^{a(1/2-\eta)}
 =\frac{p^{-1}(1+p^{-1/2-\eta}+p^{-3/2-2\eta})}
        {1-p^{-5/2-3\eta}}.
\]
The product of the first factors converges, while the second factors
over $p\mid t$ contribute $O_\eta(t^{-1+\eta})$. Hence
\begin{equation}\label{lf:square-fiber-series}
 \sum_{l\ge1}f(tl^2)l^{1/2-\eta}\ll_\eta t^{-1+\eta}.
\end{equation}
Restricting $l\asymp\sqrt{K/t}$ in
\eqref{lf:square-fiber-series} gives
\[
 \sum_{l\asymp\sqrt{K/t}}f(tl^2)
 \ll_\eta (K/t)^{-1/4+\eta}t^{-1+\eta}
 \ll_\eta K^{-1/4+2\eta},
\]
since $t\le2K$. The squarefree parts at primes dividing $c$ and the
imprimitive moduli have divisor multiplicity, so
\begin{equation}\label{lf:fiber}
 \sum_{\substack{k,g,\chi\mapsto\omega\\k\asymp K}}
       \frac{|\tau(\chi)|}{\phi(q)g_0}
       \ll_\eta(cK)^\eta K^{-1/4}.
\end{equation}
The primitive character $\omega$ need not vanish at every prime
dividing $ck$. We therefore retain $(r,ck)=1$ in the polynomial
\[
 D_{k,\chi}(s)=\sum_{\substack{r\asymp P\\(r,ck)=1}}
                 a_r\omega(r)r^{-s}.
\]
M\"obius inversion gives
\[
 \mathbf1_{(r,ck)=1}
   =\sum_{\substack{z\mid\rad(ck)\\z\mid r}}\mu(z).
\]
Apply Cauchy's inequality to this divisor sum, with the factor
$\tau(ck)\ll_\eta(cK)^\eta$.
For fixed $z$, writing $r=zn$ produces a common Dirichlet polynomial
of length $P/z$ with squared coefficient norm
\[
 \sum_{n\asymp P/z}\frac{|a_{zn}|^2}{zn}
 \ll_\eta P^\eta/z.
\]
The factor $\omega(z)z^{-it}$ has absolute value at most one and
can be included in the coefficient outside that polynomial.
The large sieve \eqref{lf:ordinary-LS}, summed over conductors
$\ll cK$, therefore contributes
\[
 \ll_\eta(cKP)^\eta\frac{c^2K^2+P/z}{z}.
\]
Applying \eqref{lf:fiber} before the large sieve and summing over
$z\ll cK$, with $\sum z^{-1}\ll\log(2cK)$ and $\sum z^{-2}\ll1$, gives
\[
 \sum_{k,g,\chi}\frac{|\tau(\chi)|}{\phi(q)g_0}
       |D_{k,\chi}(1/2+it)|^2
 \ll_\eta(cKP)^\eta K^{-1/4}(c^2K^2+P).
\]
Cauchy's inequality and the total weight $O((cK)^\eta)$ give
\[
 \begin{aligned}
 \left|\sum_{k,g,\chi}
       \frac{\tau(\chi)}{\phi(q)g_0}D_{k,\chi}(1/2+it)\right|^2
 &\le\left(\sum_{k,g,\chi}\frac{|\tau(\chi)|}{\phi(q)g_0}\right)\\
 &\quad\times\left(\sum_{k,g,\chi}\frac{|\tau(\chi)|}{\phi(q)g_0}
                   |D_{k,\chi}(1/2+it)|^2\right).
 \end{aligned}
\]
Thus
\begin{equation}\label{lf:pole-polynomial}
 \left|\sum_{k,g,\chi}
       \frac{\tau(\chi)}{\phi(q)g_0}
       D_{k,\chi}(1/2+it)\right|
       \ll_\eta(cKP)^\eta K^{-1/8}(c^2K^2+P)^{1/2}.
\end{equation}
The same argument bounds sums with additional bounded coefficients
depending on $k,g,\chi$.

At $s_1=1$, the residue is an integral over a variable of length
$H/(g_0e)$. Its cubic phase has no stationary point on the dyadic
support. Repeated integration therefore gives arbitrary decay in
$H^3/(cPK^2)$, including after any fixed number of rescaled
$r$ derivatives. Also
\[
 \mathop{\rm Res}_{s=1}L(s,\rho_\chi)
 =\prod_{p\mid\ell}(1-p^{-1})\le1.
\]
The residue's Mellin transform in $r$ is consequently bounded by
\[
 \ll_j \frac{H}{g_0e}P^{1/2}
             \left(1+\frac{H^3}{cPK^2}\right)^{-j}(1+|t|)^{-j},
 \qquad j\ge1.
\]
Thus \eqref{lf:pole-polynomial} applies with common arithmetic
coefficients and bounded Mellin weights. The factor $g_0^{-1}$ in
this bound is already included in $|\tau(\chi)|/(\phi(q)g_0)$
in \eqref{lf:pole-polynomial}.
Combining this decay with the Fourier decay in $h$ gives
\begin{equation}\label{lf:effective-H}
 \begin{aligned}
 &\sum_{\substack{H\ge1/2\\H\ {\rm dyadic}}}H
 \left(1+\frac{AH}{cP}\right)^{-j}
 \left(1+\frac{H^3}{cPK^2}\right)^{-j}\\
 &\qquad\ll_j\min\{cP/A,(cPK^2)^{1/3}\},\qquad j\ge2.
 \end{aligned}
\end{equation}
After summing over the $c^2$ pairs $(\xi,\psi)$, the residue contribution
is bounded, apart from $(cYPK)^\eta$, by
\[
 \frac{c^2}P\min\{cP/A,(cPK^2)^{1/3}\}
 K^{-1/8}(cK+\sqrt P)
 \ll \frac{c^{7/3}K^{13/24}}{P^{1/6}}
       +\frac{c^4K^{7/8}}A.
\]
Both powers of $K$ are positive. Summing over dyadic $K$ using
the decay in \eqref{lf:lengths} gives
\begin{equation}\label{lf:pole-bound}
 \ll_\eta(cYP)^\eta
       [c^{23/8}P^{3/8}Y^{-13/48}
          +c^{39/8}P^{7/8}Y^{-37/48}].
\end{equation}
The same decay applies when $cP/B<1$.

\subsubsection{Powerful integers and the arithmetic constant}

For every $p>3$,
\begin{equation}\label{lf:row-identity}
 \sum_{b\bmod p}\lambda_{a,b}(p^2)
       =\chi_p(-3)(p\mathbf1_{p\mid a}-1).
\end{equation}
All counts below are over $\mathbb F_p$. Factoring
$x^3+ax-y^3-ay=(x-y)(x^2+xy+y^2+a)$ gives
\begin{align*}
 \#\{(x,y):x^3+ax=y^3+ay\}
 &=p+\#\{(x,y):x^2+xy+y^2=-a\}\\
 &\quad-\#\{x:3x^2=-a\},\\
 \#\{b:p\nmid\Delta(a,b)\}&=p-\#\{x:3x^2=-a\}.
\end{align*}
Character orthogonality and the local recurrence therefore give
\begin{align*}
 \sum_{b\bmod p}\lambda_{a,b}(p)^2
 &=\#\{(x,y):x^3+ax=y^3+ay\}-p,\\
 \sum_{b\bmod p}\lambda_{a,b}(p^2)
 &=\#\{(x,y):x^2+xy+y^2=-a\}-p\\
 &=\sum_{x\bmod p}\chi_p(-3x^2-4a)
 =\chi_p(-3)(p\mathbf1_{p\mid a}-1).
\end{align*}
This proves \eqref{lf:row-identity}, including nodes and cusps.

Write a powerful integer prime to $6$ as $s=m^2t$, where
$m=\prod_{p^2\Vert s}p$ is squarefree, $(m,t)=1$, and every prime
exponent of $t$ is at least three. Complete the $b$ variable first.
Its period is $c_0\rad(s)$. By \eqref{lf:row-identity}, the Chinese
remainder theorem and Hasse's bound, the complete mean in $b$ has
absolute value at most
$s^\eta\prod_{p\mid m}(\mathbf1_{p\mid a}+1/p)$.
Expanding over divisors gives
\[
 \prod_{p\mid m}(\mathbf1_{p\mid a}+1/p)
 =\sum_{z\mid m}\frac zm\mathbf1_{z\mid a},\qquad
 \frac1A\sum_{|a|\ll A}\mathbf1_{z\mid a}\ll\frac1z+\frac1A.
\]
Consequently
\begin{equation}\label{lf:row-average}
 \frac1A\sum_{|a|\ll A}
       \prod_{p\mid m}(\mathbf1_{p\mid a}+1/p)
       \ll_\eta m^\eta(1/m+1/A).
\end{equation}
Choose $0<\delta<1/6$ and then $\eta>0$ sufficiently small.
The restrictions on $m,t$ give the convergent Euler product
\[
 \sum_{m,t}\frac{(m^2t)^{\delta+\eta}}{m^2\sqrt t}
 =\prod_{p>3}\left(1+p^{-2+2\delta+2\eta}
           +\sum_{j\ge3}p^{-j(1/2-\delta-\eta)}\right)<\infty.
\]
Thus, after inserting the weight $s^{-1/2}$, the contribution
of the first term in \eqref{lf:row-average} from $s>S$
is $O(S^{-\delta})$.
The second term in \eqref{lf:row-average} contributes
$O_\eta(A^{-1}U^\eta)$, after decreasing the initial small
exponents. Completing $b$ costs at most
\[
 B^{-1}\sum_{s\le U}^{\rm powerful}s^{-1/2+\eta}\rad(s)
       \ll_\eta B^{-1}U^{1/2+\eta},
\]
because $\rad(s)\le\sqrt s$ and there are $O(\sqrt U)$ powerful
integers at most $U$. Therefore the contribution from powerful
$s$ with $S<s\le U$ is
\begin{equation}\label{lf:powerful-tail}
 \ll_{\eta,\delta}S^{-\delta}+A^{-1}U^\eta+B^{-1}U^{1/2+\eta},
       \qquad\delta<1/6.
\end{equation}
For $s\le S$, completing the sums in both $a$ and $b$ has error
\[
 O_\eta\left(\frac{S^{1/2+\eta}}A+
             \frac{S^{1/2+\eta}}B+\frac{S^{1+\eta}}{AB}\right)
 =O_\eta(A^{-1}S^{1/2+\eta}),
\]
where $A\ll B$ and $S^{1/2}\le B$, as holds for our choice
\eqref{lf:parameters}. The index supported on $2,3$ has a
convergent geometric sum throughout.

Quadratic twisting of $(a,b)$ and \eqref{lf:row-identity} give
\[
 \frac1{p^2}\sum_{a,b\bmod p}\lambda_{a,b}(p^j)=0
 \quad\text{if $j$ is odd or $j=2$.}
\]
Hasse's bound therefore yields
\[
 \frac1{p^2}\sum_{a,b\bmod p}
 \frac1{1-\lambda_{a,b}(p)p^{-1/2}
             +\mathbf1_{p\nmid\Delta(a,b)}p^{-1}}
 =1+O(p^{-2}).
\]
Each local factor is positive: its reciprocal is
$1-\lambda(p)p^{-1/2}+p^{-1}>0$ at good reduction,
$1\mp p^{-1}>0$ at a node, and $1$ at a cusp.
The averaged Euler product, including the factors at $2,3$
with $\kappa$, thus converges positively. Multiplication by
$\int w>0$ gives $C_w>0$.

\subsubsection{Summation, parameters, and uniformity in the twisting prime}

First omit the twisting prime and use the cutoff $n\le U$.
Write each index as $n=k_0sr$, where
$k_0$ is supported on $2,3$, $s$ is powerful and prime to $6$, and
$r$ is squarefree and prime to $6s$. For fixed $k_0,s$, the other
local factors form a periodic weight with a divisor bound and period
$c=c_0\rad(s)$. Normalize its supremum, apply the preceding estimates,
and restore the factor $(k_0s)^{-1/2}$. The $k_0$ sums converge.
For $s\le S$ and $P\le U/(k_0s)$, the necessary Rankin estimates are
\begin{align}\label{lf:powerful-head-series}
 \sum_{s\le S}\frac{\rad(s)^7}{s^{5/2}}&\ll_\eta S^{3/2+\eta},&
 \sum_{s\le S}\frac{\rad(s)^3}{s}&\ll_\eta S^{1+\eta},\notag\\
 \sum_{s\le S}\frac{\rad(s)^{23/8}}{s^{7/8}}&\ll_\eta S^{17/16+\eta},&
 \sum_{s\le S}\frac{\rad(s)^{39/8}}{s^{11/8}}&\ll_\eta S^{25/16+\eta}.
\end{align}
All sums are over powerful integers. The first bound follows from
\[
 \sum_s\frac{\rad(s)^7}{s^{4+\eta}}
 =\prod_{p>3}\left(1+\sum_{j\ge2}p^{7-j(4+\eta)}\right)<\infty
\]
by multiplying by $S^{3/2+\eta}$. The other three use the same
calculation with denominator exponents $2+\eta$,
$31/16+\eta$ and $47/16+\eta$, respectively.
For $s>S$, use \eqref{lf:fallback} and
\begin{equation}\label{lf:powerful-fallback-series}
 \sum_{s>S}\frac{\rad(s)^{3/2}}{s^{3/2}}
 +\sum_{s>S}\frac{\rad(s)^{1/2}}s\ll_\eta S^{-1/4+\eta},
 \qquad \sum_{s\le U}\frac{\rad(s)^3}{s^2}\ll_\eta U^\eta.
\end{equation}

Equations \eqref{lf:large-g}, \eqref{lf:small-g},
\eqref{lf:pole-bound}, and
\eqref{lf:powerful-head-series}--\eqref{lf:powerful-fallback-series}
bound the normalized $r>1$ contribution by $(YU)^\eta$ times
\begin{align}\label{lf:total-error}
 &Y^{-17/12}U^2J^{1/2}S^{3/2}
 +Y^{-5/12}U^{1/2}J^{1/2}S\notag\\
 &\quad+Y^{-2/3}UJ^{-1/2}+Y^{-7/6}U^{3/2}J^{-1/2}\notag\\
 &\quad+Y^{-13/48}U^{3/8}S^{17/16}
       +Y^{-37/48}U^{7/8}S^{25/16}\notag\\
 &\quad+Y^{-2/3}US^{-1/4}+Y^{-1/3}U^{1/2}S^{-1/4}
       +Y^{-7/6}U^{3/2}+Y^{-1/2}U^{1/2}.
\end{align}
The last term includes the $h=0$ axis. Choose
\begin{equation}\label{lf:parameters}
 U=Y^{2/3+1/1000},\qquad S=Y^{1/100},\qquad J=Y^{1/200}.
\end{equation}
The limiting terms in \eqref{lf:total-error} satisfy
\[
 Y^{-2/3}UJ^{-1/2}=Y^{-2/3}US^{-1/4}=Y^{-3/2000}.
\]
Every other term has a smaller exponent, so the normalized
contribution with $r>1$ is $O(Y^{-3/2000+o(1)})$.
The contribution in \eqref{lf:powerful-tail}, with $\delta=1/7$,
has error $O(Y^{-1/700+o(1)})$. Taking the auxiliary exponents small
gives a total error $O(Y^{-1/10000})$.

Now insert the prime $d$ in Lemma~\ref{lf:main}. Since
$\chi_d(n)=0$ when $d\mid n$, the preceding factorization has
$(sr,d)=1$. The extra indicator of good reduction has period $d$.
Thus $c=c_0d\rad(s)$, with $c/c_0$ squarefree and prime to $6$.
The fixed character $\chi_d(r)$ has modulus dividing $c$ and is
absorbed into the character permutation preceding
\eqref{lf:conductor-fiber}. Thus it introduces no varying coefficient
in the large sieve. Each term in \eqref{lf:total-error} gains at
most $d^{7+\eta}$. In the powerful calculation, completing $b$
costs at most $dU^{1/2+\eta}/B$, and completing both coordinates
costs at most
$dS^{1/2+\eta}/A+d^2S^{1+\eta}/(AB)$.
The convergent tail is unchanged, and these errors are bounded by
$O_w(d^{100}Y^{-1/10000})$ uniformly in $d$.

At the prime $d$, only the coefficient of $d^0$ remains, with probability $1-1/d$
of good reduction over the complete residue system. At every other prime the quadratic twist leaves
the averaged local Euler factor unchanged, since the averages of the
coefficients at odd prime power exponents vanish.
Also $\chi_d(2)=\chi_d(3)=1$. This proves
\eqref{lf:constant}, including its positivity.
The good reduction indicator excludes singular integer models.
In the untwisted case the singular models number $O(Y^{1/6})$;
their removal costs $O(Y^{-2/3}U^{1/2+\eta})$ in the normalized mean,
which is smaller than the stated error.

For exponential smoothing, truncate at
$n\le UY^{1/100000}$; the coefficient bound gives
an exponentially small omitted tail. The error bounds in
\eqref{lf:total-error} remain valid at this slightly longer length.
Partial summation bounds the nonconstant terms. Let $a_d(n)$ denote
the average of the coefficient over a complete residue system.
The vanishing of the local means at odd exponents and at exponent two gives
\[
 \sum_n|a_d(n)|n^{\theta-1/2}\ll_{\theta,w}1,
 \qquad 0<\theta<1/4,
\]
uniformly in the twisting prime. Hence
\[
 \sum_n\frac{|a_d(n)|}{\sqrt n}
       |\mathrm{e}^{-2\pi n/U}-1|
 \ll U^{-\theta}\sum_n|a_d(n)|n^{\theta-1/2}
 \ll_{\theta,w}U^{-\theta}.
\]
This proves Lemma~\ref{lf:main}.

\subsection{A second moment over quadratic twists}\label{sec:covariance}

We average the short Dirichlet polynomials over twisting primes.
The factor $\chi_d(\Delta(a,b))$ accounts for the change in root
number when the squarefree part of $|\Delta(a,b)|/N_{E_{a,b}}$ is fixed.

Let $A\asymp Y^{1/3}$, $B\asymp Y^{1/2}$, and fix a nonnegative
smooth compactly supported weight $w(a/A,b/B)$. Let $\mathcal D$ be a set
of primes $D<d\le2D$ with $d\equiv1\pmod{24}$.
Write $K=|\mathcal D|$.
The primitive quadratic character of conductor $d$ is denoted by
$\chi_d$; in particular $\chi_d(2)=\chi_d(3)=1$.

\begin{lemma}\label{cov:hybrid}
Let $Y,M,D\ge2$ and $|a_n|,|b_d|\le1$, where the coefficients are
independent of the model and $a_n$ is independent of $d$.
For every $\eta>0$,
\begin{align}\label{cov:estimate}
 &\sum_{a,b}w(a/A,b/B)
 \left|\sum_{d\in\mathcal D}b_d\chi_d(\Delta(a,b))
 \sum_{n\le M}\frac{a_n\lambda^0_{a,b}(n)\chi_d(n)}{\sqrt n}\right|^2
 \notag\\
 &\quad\ll_{\eta,w}Y^{5/6}\left[K\log(2M)+(YDM)^\eta D^8\left(
      MY^{-1/3}+M^2Y^{-2/3}+M^3Y^{-7/6}\right)\right].
\end{align}
\end{lemma}

\begin{proof}
Expand the square and fix $d_1,d_2$. Let
$g=(d_1,d_2)$, $q=d_1d_2/g^2$, and $\ell=[d_1,d_2]$.
Apart from $a_m\overline{a_n}$, of absolute value at most one,
the factor to average over models is
\begin{equation}\label{cov:local-product}
 \chi_q(\Delta)\mathbf1_{(g,\Delta)=1}
 \lambda^0(m)\lambda^0(n)\chi_{d_1}(m)\chi_{d_2}(n).
\end{equation}
For $p>3$ and a nonsquare $u\bmod p$, the permutation
\[
 (a,b)\mapsto(u^2a,u^3b),\qquad
 \Delta\mapsto u^6\Delta,\qquad
 \lambda(p^j)\mapsto(-1)^j\lambda(p^j)
\]
shows that all local means of odd total degree vanish.

If $p\mid q$, one of $m,n$ is prime to $p$. Moreover,
\begin{equation}\label{cov:discriminant-average}
 \sum_{a,b\bmod p}\chi_p(4a^3+27b^2)
 =\chi_p(27)\bigl((p-1)-(p-1)\bigr)=0,
\end{equation}
since the sum over $b$ is $(p-1)\chi_p(27)$ for $a=0$ and
$-\chi_p(27)$ otherwise. Thus a nonzero complete average requires
$q^2\mid mn$. Its local factor at $p\mid q$ is
\[
 O\left(\sum_{\substack{j\ge2\\j\ {\rm even}}}
                  (j+1)p^{-j/2}\right)=O(p^{-1}).
\]
At $p\mid g$, both indices are prime to $p$, and the local factor
is the probability of good reduction, at most one.

For $p>3$, $p\nmid\ell$, the local factor is
$1+p^{-1}+O(p^{-2})$ by \eqref{log:local-second}; the factors
at 2 and 3 converge absolutely. Since $q=1$ or
$q=d_1d_2$, the absolute value of the complete average for this pair is
\begin{equation}\label{cov:complete-main}
 \ll\frac1q\prod_{5\le p\le M}(1+p^{-1}+O(p^{-2}))
 \ll\begin{cases}
 \log(2M),&d_1=d_2,\\
 \log(2M)/(d_1d_2),&d_1\ne d_2.
 \end{cases}
\end{equation}
Consequently
\begin{equation}\label{cov:twist-sum}
 \sum_{d_1,d_2\in\mathcal D}\left|\text{complete average}\right|
 \ll\left(K+\Bigl(\sum_{d\in\mathcal D}d^{-1}\Bigr)^2\right)
       \log(2M)\ll K\log(2M).
\end{equation}

For the completion error, write $mn=k_0sr$, where $k_0$ is supported on 2 and 3,
$s$ is powerful and prime to 6, and $r$ is squarefree and prime
to $6s$. Move $(r,\ell)$ into the periodic factor. Fix all allocations
of the prime powers in $k_0s(r,\ell)$ between $m,n$. The remaining
local product is $\lambda(r/(r,\ell))$, with period coprime to
\[
 c=c_0[\ell,\rad(s)].
\]
The fixed local factors in \eqref{cov:local-product} have period $c$
and a divisor bound. The remaining allocations with $m,n\le M$
give coefficients in the squarefree variable with a divisor bound.
Their factors $a_m\overline{a_n}\chi_{d_1}(m)\chi_{d_2}(n)$ are
independent of $(a,b)$, as required by Lemma~\ref{raw:periodic}.

For the remaining squarefree variable greater than one, that lemma
and the sums over powerful integers in \eqref{raw:powerful-series} give error
\begin{align}\label{cov:off-diagonal-error}
 \ll (YM\ell)^\eta\bigl[
 &\ell^{3/2}Y^{-2/3}M^2+\ell^{1/2}Y^{-1/3}M
 +\ell Y^{-1/2}M\notag\\
 &+\ell^3Y^{-7/6}M^3\bigr].
\end{align}
Moving $(r,\ell)$ contributes $(r,\ell)^{-1/2}$ and restricts
the remaining variable to
\[
 \frac r{(r,\ell)}\le\frac{M^2}{k_0s(r,\ell)}.
\]
There are at most $\tau(\ell)\ll_\eta\ell^\eta$ choices.

When the remaining squarefree variable is one, elementary completion
of the smooth box for a bounded function of period $c$ has normalized
error $O(c/A+c/B+c^2/(AB))$. The sums over powerful integers in the proof of
Lemma~\ref{log:short-second}, with $c\ll\ell\rad(s)$, give
\begin{equation}\label{cov:powerful-error}
 \ll (YM\ell)^\eta
 [\ell M/A+\ell M/B+\ell^2M^2/(AB)].
\end{equation}

Since $\ell\ll D^2$, the sum of
\eqref{cov:off-diagonal-error} and \eqref{cov:powerful-error}
is bounded by
\[
 (YDM)^\eta D^6
 [MY^{-1/3}+M^2Y^{-2/3}+M^3Y^{-7/6}]
\]
for each pair of twists. Sum over $O(D^2)$ pairs and combine with
\eqref{cov:complete-main}--\eqref{cov:twist-sum}. This proves
\eqref{cov:estimate}.
\end{proof}

\subsubsection{Smoothing with varying conductor}
Here $E$ is represented by its primitive short Weierstrass equation.
For fixed $k$, the dual lengths are $N_Ed^2k/U\le V$.
Truncate at $M=\max(2,VY^\xi)$, where
$\xi>0$ is fixed; Hasse's bound makes the omitted exponential tail
negligible. If $VY^\xi<1$, the whole sum is already exponentially
small. In the remaining case Mellin inversion gives
\begin{align}\label{cov:mellin-smoothing}
 &\sum_d b_d\chi_d(\Delta_E)
 \sum_{n\le M}\frac{\lambda_E(n)\chi_d(n)}{\sqrt n}
             \mathrm{e}^{-2\pi nU/(N_Ed^2k)}\notag\\
 &\quad=\frac1{2\pi i}\int_{(\sigma_0)}
 \Gamma(s)\left(\frac{N_Ek}{2\pi U}\right)^s
 \sum_d b_dd^{2s}\chi_d(\Delta_E)
 \sum_{n\le M}\frac{\lambda_E(n)\chi_d(n)}{n^{1/2+s}}\,\mathrm{d}s.
\end{align}
Take $\sigma_0=1/\log(2Y_0)$, where $Y_0$ is the height parameter
of the original integral equations, before passing to their
primitive representatives. All parameters have polynomial size in $Y_0$,
so the real powers in \eqref{cov:mellin-smoothing} are bounded.
Also $|N_E^{it}|=1$, and
\begin{equation}\label{eq:gamma-integral}
 \int_{\mathbb R}|\Gamma(\sigma_0+it)|\,\mathrm{d}t
 \ll 1+\int_0^1\frac{\mathrm{d}t}{\sqrt{\sigma_0^2+t^2}}
 \ll\log(2/\sigma_0)\ll\log\log(3Y_0).
\end{equation}
Here Stirling's formula bounds the tails. Minkowski's inequality
and Lemma~\ref{cov:hybrid}, with $a_n=n^{-\sigma_0-it}$, now give
\begin{align}\label{cov:smoothed-bound}
 &\sum_Ew_Y(E)\left|
   \sum_{d\in\mathcal D}b_d\chi_d(\Delta_E)
       S_{N_Ed^2k/U}(E^{(d)})\right|^2\notag\\
 &\quad\ll_{\eta,w}Y^{5/6}(\log\log(3Y_0))^2
 \biggl[K\log(2M)\notag\\
 &\hspace{30mm}+(YDM)^\eta D^8
 \left(MY^{-1/3}+M^2Y^{-2/3}+M^3Y^{-7/6}\right)\biggr].
\end{align}
The exponentially small truncation error is absorbed in this bound.
The sum over $E$ is over primitive equations: after Mellin inversion,
only the squared polynomial sum is enlarged to all integer models.

\subsection{A count involving the discriminant and conductor}\label{sec:conductor-tail}

The conductor divides the minimal discriminant
\cite[Proposition~C.16.2]{Silverman}, hence also $|\Delta(a,b)|$,
even if the equation is nonminimal.
Let $R(a,b)$ be the squarefree part of the positive integer
$|\Delta(a,b)|/N_{E_{a,b}}$.

\begin{lemma}\label{tail:ratio}
Let $A\asymp Y^{1/3}$ and $B\asymp Y^{1/2}$, with fixed comparison
constants, and let $Y\ge2$, $T\ge1$. Then
\begin{equation}\label{tail:ratio-bound}
\begin{aligned}
 &\#\{(a,b)\in\mathbb Z^2:|a|\le A,\ |b|\le B,\
       \Delta(a,b)\ne0,\ R(a,b)>T\}\\
 &\qquad\ll \frac{Y^{5/6}}{T}(\log(2T))^3+Y^{2/3}(\log(2Y))^4.
\end{aligned}
\end{equation}
No primitivity condition is required.
\end{lemma}

\begin{proof}
Write $F(a,b)=4a^3+27b^2$ and first count pairs with
$r^2\mid F(a,b)$ for some squarefree $r>T$, $(r,6)=1$.
The pairs with $a=0$ contribute $O(B)$.

For $a\ne0$, define
$\rho(r^2;a)=\#\{b\bmod r^2:F(a,b)\equiv0\pmod{r^2}\}$.
Hensel lifting and the Chinese remainder theorem give
\[
 \rho(p^2;a)\le
 \begin{cases}2,&p\nmid a,\\p,&p\mid a,\end{cases}
 \qquad
 \rho(r^2;a)\le2^{\omega(r)}(a,r).
\]
Since
\[
 \sum_{0<|a|\le A}(a,r)
 =2\sum_{g\mid r}\varphi(g)\lfloor A/g\rfloor
 \le2A\tau(r),
\]
the number of pairs for a fixed $r$ is
\[
 \ll (1+B/r^2)\sum_{0<|a|\le A}\rho(r^2;a)
 \ll A4^{\omega(r)}(1+B/r^2).
\]
Thus, for $1\le T<Z$, comparison with the fourfold divisor
function $\tau_4$ gives
\begin{align}\label{tail:small-divisor}
 &\sum_{\substack{T<r\le Z\\r\ {\rm squarefree}\\(r,6)=1}}
 \#\{(a,b):0<|a|\le A,\ |b|\le B,\ r^2\mid F(a,b)\}\notag\\
 &\qquad\ll AB\sum_{r>T}\frac{\tau_4(r)}{r^2}
            +A\sum_{r\le Z}\tau_4(r)\notag\\
 &\qquad\ll \frac{AB}{T}(\log(2T))^3+AZ(\log(2Z))^3.
\end{align}
For $T\ge Z$ the sum is empty.

To count the pairs with $r>Z$ and $F(a,b)\ne0$, write uniquely
\[
 F(a,b)=\ell q^2,\qquad q>0,\qquad \ell\text{ signed squarefree}.
\]
Then $r>Z$ and $r^2\mid F(a,b)$ imply
$q>Z$ and $0<|\ell|\ll Y/Z^2$. For fixed $a\ne0$ and $\ell$,
\begin{equation}\label{tail:norm-equation}
 (27b)^2-3\ell(3q)^2=-108a^3.
\end{equation}
If $\ell=3$, factor $(27b-9q)(27b+9q)=-108a^3$.
Otherwise, in $K=\mathbb Q(\sqrt{3\ell})$, let
\[
 \alpha=27b+3q\sqrt{3\ell}\in\mathcal O_K,
 \qquad N_{K/\mathbb Q}(\alpha)=-108a^3.
\]
The possible principal ideals satisfy
\[
 \#\{\mathfrak a\subset\mathcal O_K:
          N\mathfrak a=108|a|^3\}
 \le\prod_{p^j\parallel108|a|^3}(j+1)
 =\tau(108|a|^3).
\]
An imaginary quadratic field has at most six generators for each
principal ideal. In a real quadratic field,
\[
 |\ell|q^2\ll Y,\quad |N(\alpha)|\ge1
 \quad\Longrightarrow\quad
 Y^{-1/2}\ll|\alpha^{(i)}|\ll Y^{1/2}\quad(i=1,2).
\]
Generators differ by $\pm\varepsilon_K^j$, where
$\varepsilon_K\ge(1+\sqrt5)/2$. Hence the number in this box is
\[
 \ll 1+\frac{\log(2Y)}{\log\varepsilon_K}\ll\log(2Y).
\]
In all cases the number of $(b,q)$ is
$O(\tau(108|a|^3)\log(2Y))$, uniformly in $\ell$.
Using $\tau(108|a|^3)\ll\tau_4(|a|)$, we obtain
\begin{align}\label{tail:large-divisor}
 &\#\{(a,b):0<|a|\le A,\ |b|\le B,\ F(a,b)\ne0,
                    \ \exists r>Z,\ r^2\mid F(a,b)\}\notag\\
 &\qquad\ll \frac{Y}{Z^2}\log(2Y)
       \sum_{0<|a|\le A}\tau_4(|a|)
 \ll A(Y/Z^2)(\log(2Y))^4.
\end{align}
Taking $Z=Y^{1/3}$ in
\eqref{tail:small-divisor}--\eqref{tail:large-divisor}, and adding
the $O(B)$ pairs with $a=0$, gives
\begin{equation}\label{tail:square-divisor}
\begin{aligned}
 &\#\{(a,b):\Delta(a,b)\ne0,\
       \exists r>T,\ r\ {\rm squarefree},\
       (r,6)=1,\ r^2\mid F(a,b)\}\\
 &\qquad\ll \frac{Y^{5/6}}{T}(\log(2T))^3
              +Y^{2/3}(\log(2Y))^4.
\end{aligned}
\end{equation}

To apply \eqref{tail:square-divisor} to $R(a,b)$, recall that at
$p>3$ the conductor exponents for good, multiplicative and
additive reduction are $0,1,2$, respectively
\cite[Appendix~C, \S16, p.~450]{Silverman}. Write $\Delta_{\min}$
for the minimal discriminant. Then $p\mid R(a,b)$ excludes good
reduction and implies
\[
 v_p(\Delta_{\min})\in
 \begin{cases}
 \{2,4,6,\ldots\},&\text{multiplicative reduction},\\
 \{3,5,7,\ldots\},&\text{additive reduction}.
 \end{cases}
\]
Replacing a minimal integral equation by another integral equation
for the same curve increases the discriminant valuation by a
nonnegative multiple of twelve
\cite[Table~III.3.1]{Silverman}, so
\[
 p\mid R(a,b),\ p>3\quad\Longrightarrow\quad p^2\mid F(a,b).
\]
Consequently
\[
 \left(\frac{R(a,b)}{(R(a,b),6)}\right)^2\mid F(a,b),
 \qquad \frac{R(a,b)}{(R(a,b),6)}\ge\frac{R(a,b)}6.
\]
Apply \eqref{tail:square-divisor} with $T/6$; bounded $T$ is trivial.
\end{proof}

\subsection{Completion of the lower bound}\label{sec:lower-bridge}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:first-moment}]
Fix a nonnegative smooth weight $w$, of positive integral,
supported in a compact rectangle in the positive quadrant, and write
$w_Y(a,b)=w(a/Y^{1/3},b/Y^{1/2})$.
Let $\delta=\min(\varepsilon/10,1/100)$ and choose
\begin{equation}\label{bridge:parameters}
 \sigma=1/1000,\qquad U=Y^{2/3+\sigma},\qquad
 D=(\log Y)^{1+\delta}.
\end{equation}
Let $\mathcal P_D$ be the primes $D<d\le2D$ with
$d\equiv1\pmod{24}$, and let $K=|\mathcal P_D|$.
The prime number theorem gives $K\asymp D/\log D$.
Lemma~\ref{lf:main} gives
\begin{equation}\label{bridge:unsigned}
 \sum_{a,b}w_Y(a,b)
 \sum_{\substack{d\in\mathcal P_D\\(d,\Delta(a,b))=1}}
 \sum_{n\ge1}\frac{\lambda^0_{a,b}(n)\chi_d(n)}{\sqrt n}\mathrm{e}^{-2\pi n/U}\gg Y^{5/6}K.
\end{equation}
Here $D^{-1}+D^{100}Y^{-1/10000}=o(1)$, so the error in
Lemma~\ref{lf:main} is smaller than its positive main term.

For $\kappa(a,b)=1$, write uniquely
\begin{equation}\label{bridge:raw-scale}
 (a,b)=(v^4a_0,v^6b_0),\qquad (v,6)=1,
 \qquad E=E_{a_0,b_0},\qquad Y_v=Y/v^{12}.
\end{equation}
Here $(a_0,b_0)$ gives the primitive representative of $E$.
The weight becomes $w_{Y_v}(E)$ and $N_E\ll_wY_v$.
For $(d,\Delta(a,b))=1$, twisting gives
\begin{equation}\label{bridge:twist-identities}
 \lambda_{E^{(d)}}(n)=\lambda_E(n)\chi_d(n),\qquad
 N_{E^{(d)}}=N_Ed^2,\qquad
 \epsilon_{E^{(d)}}=\epsilon_E\chi_d(-N_E).
\end{equation}
Indeed, the twisted equation has
\[
 \Delta_{E^{(d)}}=d^6\Delta_E,\qquad
 c_4(E^{(d)})=d^2c_4(E).
\]
It is primitive, with additive reduction at $d$ and unchanged
reduction type at $p>3$, $p\ne d$. At 2 and 3 the curves are
locally isomorphic, since $d\equiv1\pmod{24}$ is a local square.
Thus the conductor exponents satisfy
\[
 v_p(N_{E^{(d)}})=\begin{cases}2,&p=d,\\v_p(N_E),&p\ne d,\end{cases}
\]
by \cite[Remark~VII.1.1, Proposition~VII.5.1, and Appendix~C, \S16]{Silverman}.
The root number identity is \cite[equation~(1.1)]{HeathBrownRank}.
Define
\begin{equation}\label{bridge:formal-positive}
 L^0_{a,b;d}(1/2):=P_{E^{(d)},v}(1/2)L(1/2,E^{(d)})\ge0,
\end{equation}
and set this value to zero when $\kappa(a,b)=0$.
For the pairs with $\kappa(a,b)=1$, applying \eqref{eq:deleted-AFE}
after twisting gives
\begin{align}\label{bridge:afe}
 L^0_{a,b;d}(1/2)
 ={}&\sum_{n\ge1}\frac{\lambda^0_{a,b}(n)\chi_d(n)}{\sqrt n}
                   \mathrm{e}^{-2\pi n/U}\notag\\
 &+\epsilon_E\chi_d(-N_E)
 \sum_{k\mid\rad(v)^2}\frac{\rho_{E,v}(k)\chi_d(k)}{\sqrt k}
 S_{N_Ed^2k/U}(E^{(d)}).
\end{align}

We show that the total dual contribution in \eqref{bridge:afe}
is $o(Y^{5/6}K)$. By \eqref{eq:rho-bound},
\begin{equation}\label{bridge:rho}
 \sum_{k\mid\rad(v)^2}\sup_E\frac{|\rho_{E,v}(k)|}{\sqrt k}
 \le F(v).
\end{equation}
The dual lengths and cutoffs are
\[
 N_Ed^2k/U\le V_v:=C_wY^{1/3-\sigma}D^2v^{-10},
 \qquad M_v=\max(2,V_vY^{\sigma/4}).
\]
The range $V_vY^{\sigma/4}<1$ is exponentially small. In the remaining
range,
\[
 M_v\le2V_vY^{\sigma/4},\qquad
 Y_v\gg_wY^{3/5+9\sigma/10}D^{-12/5}\longrightarrow\infty.
\]
At height $Y_v$, the three terms inside parentheses in
\eqref{cov:estimate} satisfy
\begin{align}\label{bridge:covariance-ratios}
 M_vY_v^{-1/3}&\ll Y^{-3\sigma/4}D^2v^{-6},\notag\\
 M_v^2Y_v^{-2/3}&\ll Y^{-3\sigma/2}D^4v^{-12},\\
 M_v^3Y_v^{-7/6}&\ll
 Y^{-1/6-9\sigma/4}D^6v^{-16}.\notag
\end{align}
For $0<\eta<\sigma/8$, their total contribution to
\eqref{cov:estimate} is
\[
 \ll Y^{2\eta-3\sigma/4}D^{14}\ll Y^{-\sigma/3}.
\]
Equations \eqref{cov:smoothed-bound} and
\eqref{log:short-second-bound}, with the gamma bound
\eqref{eq:gamma-integral}, therefore give
\begin{align}\label{bridge:dual-second-moments}
 &\sum_Ew_{Y_v}(E)\left|
    \sum_{d\in\mathcal P_D}b_d\chi_d(\Delta_E)
       S_{N_Ed^2k/U}(E^{(d)})\right|^2
     \ll_wY_v^{5/6}K(\log Y)(\log\log Y)^2,\notag\\
 &\sum_{\substack{E\\d\nmid\Delta_E}}w_{Y_v}(E)
       |S_{N_Ed^2k/U}(E^{(d)})|^2
     \ll_wY_v^{5/6}(\log Y)(\log\log Y)^2.
\end{align}
These estimates are uniform for $|b_d|\le1$, $d\in\mathcal P_D$
and $k\mid\rad(v)^2$.

Let $W=(\log Y)^{11/18+\delta/2}$ and first take $v\le W$.
The squarefree part $R(E)$ of $|\Delta_E|/N_E$ satisfies
\begin{equation}\label{bridge:root-correction}
 \chi_d(-N_E)=\chi_d(\Delta_E)\chi_d(R(E)),
\end{equation}
because $\Delta_E<0$ on the support.
For $R(E)=r\le D$, absorb $\chi_d(kr)$ and $(d,v)=1$
into the coefficients $b_d$ in \eqref{bridge:dual-second-moments}.
Let
\[
 F_{v,r}=\sum_{\substack{E\ {\rm primitive}\\R(E)=r}}w_{Y_v}(E).
\]
Let $m=r/(r,6)$. Since $m^2\mid4a_0^3+27b_0^2$ and $m\ge r/6$,
the congruence count in Lemma~\ref{tail:ratio} gives
\begin{align}\label{bridge:individual-squareclass}
 F_{v,r}
 &\ll_w(1+Y_v^{1/2}/m^2)
       2^{\omega(m)}\sum_{1\le a_0\le C_wY_v^{1/3}}(a_0,m)\notag\\
 &\ll_w4^{\omega(r)}
       \left(Y_v^{5/6}r^{-2}+Y_v^{1/3}\right).
\end{align}
Thus
\[
 \sum_{r\le D}F_{v,r}^{1/2}
 \ll_wY_v^{5/12}\sum_{r\le D}\frac{\tau(r)}r
       +Y_v^{1/6}\sum_{r\le D}\tau(r)
 \ll_wY_v^{5/12}(\log(2D))^2+Y_v^{1/6}D\log(2D).
\]
For fixed $v,k$, Cauchy's inequality and the first bound in
\eqref{bridge:dual-second-moments} bound the contribution from
$R(E)\le D$ by
\begin{align*}
 &\ll_w\bigl(Y_v^{5/6}K\log Y\bigr)^{1/2}\log\log Y
             \sum_{r\le D}F_{v,r}^{1/2}\\
 &\ll_wY_v^{5/6}(K\log Y)^{1/2}\log\log Y
       \left((\log(2D))^2+Y_v^{-1/4}D\log(2D)\right).
\end{align*}
For $R(E)>D$, use \eqref{tail:ratio-bound} with $T=D$ and the second bound in
\eqref{bridge:dual-second-moments}. After summing over $d$,
\begin{align*}
 &\ll_wK\left(\frac{Y_v^{5/6}}D(\log(2D))^3
                      +Y_v^{2/3}(\log Y)^4\right)^{1/2}
           (Y_v^{5/6}\log Y)^{1/2}\log\log Y\\
 &\ll_wY_v^{5/6}K (\log Y)^{1/2}\log\log Y
       \left(D^{-1/2}(\log(2D))^{3/2}+Y_v^{-1/12}(\log Y)^2\right).
\end{align*}
Sum the coefficient majorants using \eqref{bridge:rho}.
The two error terms are summable because
\[
 Y_v^{5/6}Y_v^{-1/4}=Y^{7/12}v^{-7},\qquad
 Y_v^{5/6}Y_v^{-1/12}=Y^{3/4}v^{-9},\qquad
 \sum_v\frac{F(v)}{v^j}<\infty\quad(j=7,9).
\]
Summing over $v\le W$ gives
\begin{align}\label{bridge:small-v-dual}
 \ll_w Y^{5/6}K\biggl[
 &\left(\frac{\log Y}{K}\right)^{1/2}\log\log Y
       \left((\log(2D))^2+Y^{-1/4}D\log(2D)\right)\notag\\
 &+\left(\frac{\log Y}{D}\right)^{1/2}(\log(2D))^{3/2}\log\log Y
 +Y^{-1/12}(\log Y)^{5/2}\log\log Y\biggr]
 =o(Y^{5/6}K).
\end{align}
The first two relative errors are
$O_\delta((\log Y)^{-\delta/2}(\log\log Y)^{7/2})$.
For $v>W$, the second bound in \eqref{bridge:dual-second-moments} and
\eqref{eq:deletion-average} give
\begin{align}\label{bridge:large-v-dual}
 &\ll_wY^{5/6}K (\log Y)^{1/2}\log\log Y
 \sum_{v>W}F(v)v^{-10}\notag\\
 &\ll_wY^{5/6}K (\log Y)^{1/2}\log\log Y\,W^{-9}
 =o(Y^{5/6}K).
\end{align}
Combining
\eqref{bridge:unsigned}, \eqref{bridge:afe},
\eqref{bridge:small-v-dual} and \eqref{bridge:large-v-dual} gives
\begin{equation}\label{bridge:raw-lower}
 \sum_{a,b}w_Y(a,b)
 \sum_{\substack{d\in\mathcal P_D\\(d,\Delta(a,b))=1}}
       L^0_{a,b;d}(1/2)\gg_wY^{5/6}K.
\end{equation}

To pass from \eqref{bridge:raw-lower} to a sum over distinct curves,
we bound the total weight with which each curve is counted.
Let $X=C_0YD^6$, where $C_0$ is a sufficiently large fixed
constant depending on the support of $w$.
For $G=E^{(d)}$ arising from $(a,b)=(v^4a_0,v^6b_0)$,
\[
 a_G=d^2a_0>0,\qquad b_G=d^3b_0,\qquad
 h(G)=d^6h(E)\le X/v^{12}.
\]
For a fixed $G$, the squares of its possible twisting primes all
divide $a_G$, so
\begin{equation}\label{bridge:twist-multiplicity}
 \#\{\text{such }d\in\mathcal P_D\}
 \le\frac{\log a_G}{2\log D}\ll_w\frac{\log Y}{\log D}.
\end{equation}
Each such $d$ determines $(a_0,b_0)=(a_G/d^2,b_G/d^3)$.

For each fixed $v$, we bound the sum of central values over these curves using
\eqref{eq:first-moment-upper}, which is deduced from
Lemmas~\ref{lf:main} and~\ref{log:short-second} in
Section~\ref{sec:upper-bound}.
By \eqref{bridge:rho}, \eqref{eq:deletion-average} and
\eqref{bridge:twist-multiplicity}, the central contribution
of $v>W$ is
\begin{align}\label{bridge:large-v-central}
 &\ll_w\frac{\log Y}{\log D}\sum_{v>W}F(v)
          \sum_{h(G)\le X/v^{12}}L(1/2,G)\notag\\
 &\ll_w\frac{X^{5/6}(\log Y)^{3/2}\log\log Y}{\log D}\,W^{-9}
 \ll_wY^{5/6}K D^4(\log Y)^{3/2}\log\log Y\,W^{-9}
 =o(Y^{5/6}K).
\end{align}
Here $D^4(\log Y)^{3/2}W^{-9}=(\log Y)^{-\delta/2}$.
For bounded heights the upper estimate is understood with
$\log(3H)$ in place of $\log H$; this only changes its constant.
By positivity, the contribution with $v\le W$ still satisfies
\eqref{bridge:raw-lower}.

For a fixed curve $G$, the total weight of its representations
with $v\le W$ is at most
\[
 \ll_w\frac{\log Y}{\log D}\sum_{v\le W}F(v)
 \ll_w\frac{W(\log Y)}{\log D},
\]
by \eqref{bridge:twist-multiplicity} and \eqref{eq:deletion-average}.
Hence
\begin{equation}\label{bridge:primitive-transfer}
 \sum_{h(G)\le X}L(1/2,G)
 \gg_w \frac{Y^{5/6}K\log D}{W(\log Y)}
 \asymp_w\frac{X^{5/6}}{D^4W(\log Y)}.
\end{equation}
Finally,
\[
 D^4W(\log Y)=(\log Y)^{101/18+(9/2)\delta},\qquad
 \log X=\log Y+6(1+\delta)\log\log Y+O_w(1)\asymp\log Y.
\]
Since $(9/2)\delta<\varepsilon$, \eqref{bridge:primitive-transfer}
gives the lower bound in \eqref{eq:first-moment-bounds}.
Since $Y\mapsto C_0Y(\log Y)^{6(1+\delta)}$ is continuous
and increasing for large $Y$, the bound holds for every
sufficiently large $X$.
\end{proof}

\section{The upper bound}\label{sec:upper-bound}
\label{sec:upper-completion}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:first-moment}]
We prove
\begin{equation}\label{eq:first-moment-upper}
 \sum_{E\in\cE(X)}L(1/2,E)
 \ll X^{5/6}(\log X)^{1/2}\log\log(3X).
\end{equation}
Choose the nonnegative smooth weight $w\ge1$ on $[-1,1]^2$
and take
\[
 \sigma=\frac1{1000},
 \qquad U=X^{2/3+\sigma}.
\]
The untwisted case of Lemma~\ref{lf:main} gives
\begin{equation}\label{log:upper-unsigned}
 \left|\sum_{\Delta(a,b)\ne0}w_X(a,b)S_U^0(a,b)\right|
 \ll_w X^{5/6}.
\end{equation}
It remains to bound the dual term in \eqref{eq:deleted-AFE}.
For fixed $v$, let $Y_v=X/v^{12}$. For every
$k\mid\rad(v)^2$, its length is at most
$V_v=C_wX^{1/3-\sigma}v^{-10}$, by \eqref{eq:dual-length}.
If $V_vX^{\sigma/4}<1$, the exponential kernel makes this contribution
smaller than every fixed negative power of $X$.
Otherwise, truncate at $M_v=\max(2,V_vX^{\sigma/4})$; by
$|\lambda_E(n)|\le\tau(n)$, the omitted tail has the same property,
uniformly in $E$ and $k$. Here $M_v\le2V_vX^{\sigma/4}$, and
$Y_v\gg_wX^{3/5+9\sigma/10}$ tends to infinity.
The three terms inside parentheses in \eqref{log:short-second-bound} are
\begin{align*}
 M_vY_v^{-1/3}&\ll X^{-3\sigma/4}v^{-6},\\
 M_v^2Y_v^{-2/3}&\ll X^{-3\sigma/2}v^{-12},\\
 M_v^3Y_v^{-7/6}&\ll X^{-1/6-9\sigma/4}v^{-16}.
\end{align*}
With $0<\eta<\sigma/8$ and $Y_vM_v\ll_wX^2$, the error in
\eqref{log:short-second-bound} is
\[
 \ll_wX^{2\eta-3\sigma/4}=O_w(1),
\]
uniformly in $v$.

Apply Mellin inversion as in \eqref{cov:mellin-smoothing}, with
one polynomial and no twist, on $\Re s=1/\log X$.
The real powers are bounded and $|N_E^{it}|=1$.
Minkowski's inequality, \eqref{eq:gamma-integral}, and
Lemma~\ref{log:short-second} with $a_n=n^{-1/\log X-it}$ give
\begin{equation}\label{log:upper-dual-norm}
 \left(\sum_Ew_{Y_v}(E)|S_{N_Ek/U}(E)|^2\right)^{1/2}
 \ll_w Y_v^{5/12}(\log X)^{1/2}\log\log(3X).
\end{equation}
Here only the squared polynomial sum is enlarged to integer models.

By Cauchy's inequality, \eqref{eq:rho-bound} and
$\sum_Ew_{Y_v}(E)\ll_wY_v^{5/6}$, the dual contribution is
\begin{align*}
 &\le\sum_vF(v)\left(\sum_Ew_{Y_v}(E)\right)^{1/2}
       \sup_{k\mid\rad(v)^2}
       \left(\sum_Ew_{Y_v}(E)|S_{N_Ek/U}(E)|^2\right)^{1/2}\\
 &\ll_wX^{5/6}(\log X)^{1/2}\log\log(3X)
       \sum_{v\ge1}\frac{F(v)}{v^{10}}
 \ll_wX^{5/6}(\log X)^{1/2}\log\log(3X).
\end{align*}
Combine this with \eqref{eq:positive-enlargement},
\eqref{eq:deleted-AFE} and \eqref{log:upper-unsigned} to obtain
\eqref{eq:first-moment-upper}.
\end{proof}

\section{Application to Tate--Shafarevich groups}\label{sec:applications}

\begin{proof}[Proof of Corollary~\ref{cor:sha-average}]
Theorem~\ref{thm:first-moment} and \eqref{eq:count-conductor} give
\[
 \frac1{|\cE(X)|}\sum_{E\in\cE(X)}L(1/2,E)=X^{o(1)}.
\]
This is \cite[Conjecture~6.3.2]{PPVW}, since their $L(E,1)$ is
our $L(1/2,E)$. Under BSD, \cite[Theorem~6.4.2(c)]{PPVW}
now gives \eqref{eq:sha-average}.
\end{proof}

\begingroup
\renewcommand{\addcontentsline}[3]{}
\section*{Declaration of AI use}
The author selected the research problem and contributed to the
development of the proof strategies. Codex was used,
under the author's direction, to develop arguments,
check calculations, and draft and revise the manuscript.
The author is responsible for the final content.
\endgroup

\end{document}